\documentclass[11pt]{amsart}
\usepackage{amssymb,booktabs}
\usepackage[margin=1.15in]{geometry}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{computation}[theorem]{Computation}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Cs}{\C^{*}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\one}{\mathbf{1}}

\newcommand{\bx}[3]{n[#1\,|\,#2\,|\,#3]}

\title[The maximum likelihood eliminant of $3\times3\times3$ tables]{The boundary structure of the maximum likelihood eliminant of $3\times3\times3$ tables}
\author{Shankar Sivarajan}
\makeatletter
\g@addto@macro\@setauthors{%
  \begin{center}\footnotesize
  Department of Computational Medicine and Bioinformatics\\
  University of Michigan, Ann Arbor, MI, USA\\
  \href{mailto:sivarajn@umich.edu}{\texttt{sivarajn@umich.edu}}
  \end{center}}
\makeatother

\begin{document}

\begin{abstract}
The maximum likelihood estimate of the no-three-way interaction model for $3\times3\times3$ contingency tables is an algebraic function of the table $n$, and each fitted cell is a root of a polynomial $E(x;n)$ of degree $511$ in $x$, the maximum likelihood degree of the model. We describe the structure of this polynomial at the boundary. Conjecturally, the leading and constant coefficients factor completely into $103$ linear forms in the counts with coefficients $\pm1$: two-way margins, sums over pairs of complementary boxes, a staircase set, boxes with a full side, the total, and differences of two boxes. We explain each exponent as the Euler characteristic of a boundary stratum, satisfying the conservation identity $870=511+359$ between the $60$ vanishing strata, the interior torus, and the $43$ blow-up strata. On the hyperplane of a form, critical points of the likelihood escape along the coefficient vector of the form, either onto a facet, where the count is the maximum likelihood degree of a model with structural zeros, or into the zero-margin locus of a box, where the count is the Euler characteristic of an explicit residual variety. Up to symmetry, under the assumption that escaping branches move along these vectors, these eight types are the only forms with coefficients in $\{-1,0,1\}$ having this property.

The valuations force factors of the coefficients, and near each hyperplane the eliminant splits into the eliminant of the surviving roots and a boundary eliminant on the stratum, which share a collision discriminant at their meeting degree. We reduce the boundary system on each of the $325$ boundary hyperplanes (under all table symmetries) to an explicit eliminant: in closed form for the $99$ facets of exponent one, the junction branch of valuation $-2$ on $N=0$, the $81$ difference forms of exponent four (where the boundary system decouples into two univariate quadratics), the $27$ boxes $B_{223}$ of exponent six, and the $81$ box pairs $P_{112},P_{122}$ of exponent seventeen; for the $9$ slabs, to the $29$ critical points of a master function on the flow space of $K_{3,3}$; and for the $27$ margins, to the $169$ critical points of the model with structural zeros. While the $103$ active forms with $\lambda_{111}\neq0$ send escaping roots to $0$ or $\infty$, on the $222$ neutral boundary hyperplanes with $\lambda_{111}=0$ the escaping roots converge to finite nonzero values of $p_{111}$, so that for $n_0$ on such a hyperplane, $E(x;n_0)$ factors in $\Q(n_0)[x]$. Across all $189$ symmetry types of pairs of active boundary forms, the numbers of jointly escaping branches coincide with the end-coefficient exponents of the boundary eliminants and yield a two-regime restriction law for every cofactor $Q_k$, consisting of same-side codimension-two tents and opposite-side interior plateaus. Finally, we conjecture that the eliminant is the residual resultant of the margin conditions on the no-three-way interaction toric variety: for a generic scaling of the model, the eliminant has degree $2{,}457$, and as the scaling tends to the uniform one, $1{,}946$ of its roots escape along the same vectors into the zero-margin loci of the four box types. Some of these statements are proved, some only under stated hypotheses, and the others are conjectures supported by exact, modular, and numerical computation.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

For a three-way table $n=(n_{ijk})$, the no-three-way interaction model consists of the positive tables $p_{ijk}=a_{ij}b_{ik}c_{jk}$. Its maximum likelihood estimate $\hat p$ is the unique positive table of this form with the two-way margins of $n$ (Birch~\cite{Birch}), and the complex tables of this form with the margins of $n$ are the critical points of the likelihood. For $3\times3\times3$ tables, there are $511$ of them for generic $n$~\cite{SivarajanMLD}. Fixing the cell $111$, the values $\hat p_{111}$ at all critical points are the roots of a polynomial
\[
E(x;n)=\sum_{k=0}^{511}c_k(n)\,x^k,
\]
the eliminant of $p_{111}$, which we normalize to have coprime integer polynomial coefficients (fixed up to sign by requiring $c_{511}(n)>0$ on positive tables). Since a critical point scales with $n$, $c_k$ is homogeneous of degree $\deg c_0-k$.

When one variable is binary, the eliminant is an explicit determinant~\cite{SivarajanBinary}, and for two-way tables with arbitrary margins, it is the resultant of the margin conditions on a Segre variety~\cite{SivarajanSinkhorn}. No such formula is known for $3\times3\times3$ tables, and the coefficients of the eliminant are large. This paper describes its structure at the boundary, in a form we expect any formula to reproduce.

\subsection*{Results}
Write $\bx RCK$ for the sum of $n_{ijk}$ over $i\in R$, $j\in C$, $k\in K$, with a dot or subscript $+$ denoting summation over all three levels (so $n_{11+}=\bx11\cdot$). Section~\ref{sec:forms} introduces eight types of linear forms: margins, box pairs $\bx RCK+\bx{R^c}{C^c}{K^c}$, a staircase, boxes $B$ with a full side, the total $N$, and differences $D$ of two boxes. Each form is $\lambda\cdot n$ for a vector $\lambda\in\{-1,0,1\}^{27}$ with no three-way interaction.

\begin{itemize}
\item The end coefficients are products of these $103$ forms (Conjecture~\ref{conj:ends}, verified on $633$ exact eliminants computed with \texttt{msolve}~\cite{msolve}): $c_0$ has degree $870$ ($60$ constant-side forms) and $c_{511}$ has degree $359$ ($43$ lead-side forms).
\item On the hyperplane $\lambda\cdot n=0$ the escaping critical points move along $\pm\lambda$, and the exponent is the Euler characteristic of a boundary stratum (Conjecture~\ref{conj:chi}, Section~\ref{sec:chi}). For facets this is the maximum likelihood degree of a model with structural zeros. For the box types it is the Euler characteristic of a residual variety over the zero-margin locus of the box. For example, the slab $\bx{12}{\cdot}{\cdot}$ has exponent $-29$, computed from the flow polynomial of $K_{3,3}$. For $N$ the exponent is $-17$, given by the Euler characteristic $17$ of the zero-margin locus of the model. By homogeneity the exponents satisfy the conservation law $870=511+359$.
\item Up to symmetry, among forms with coefficients in $\{-1,0,1\}$ and assuming that escaping branches move along $\pm\lambda$, these are the only such forms (Computation~\ref{prop:complete}).
\item The valuations force a factor $F_k(n)$ of every coefficient $c_k(n)=F_k(n)Q_k(n)$ (Proposition~\ref{prop:newton}). Near any of the $325$ boundary hyperplanes $\ell=0$ under the full table symmetry group ($60$ with $v_{111}=1$, $222$ with $v_{111}=0$, and $43$ with $v_{111}=-1$), the eliminant splits into the eliminant $E_{\mathrm{surv}}$ of the surviving roots and a boundary eliminant $E_\ell$ attached to the stratum, sharing a collision discriminant $\Delta_\ell(n_0)$ (Conjecture~\ref{conj:restrict}). We derive closed-form boundary algebras for the facets of exponent one (Proposition~\ref{prop:rational}), the junction branch of valuation $-2$ on $N=0$ (Proposition~\ref{prop:junction}), the difference forms $D$ of exponent four (Proposition~\ref{prop:diff}), the boxes $B_{223}$ of exponent six (Proposition~\ref{prop:b223}), and the box pairs $P_{112},P_{122}$ of exponent seventeen (Proposition~\ref{prop:p112}); give explicit boundary systems for the slabs and the margins (Section~\ref{sec:middle}); and show that, under a nondegeneracy assumption, $E_\ell(x;n_0)$ divides $E(x;n_0)$ in $\Q(n_0)[x]$ on the $222$ neutral hyperplanes ($v_{111}=0$) (Proposition~\ref{prop:neutral}).
\item Across all $189$ symmetry types of pairs of the $103$ active forms, the codimension-two overlap counts $m(\ell_1,\ell_2)$ equal the end-coefficient exponents of the boundary eliminants $E_{\ell_1}$ (Conjecture~\ref{conj:pairs}, verified for the end coefficients on $323$ boundary eliminants covering all pair types with $m>0$, and for the middle coefficients on all $3{,}540$ coefficients of $60$ boundary eliminants) and govern the restriction of every cofactor $Q_k$ to $\ell=0$ through a two-regime law with same-side tents and opposite-side interior plateaus (Conjecture~\ref{conj:interior}). The law is consistent with all $96{,}768$ codimension-two coefficient orders, of which all but $7$ equal the prediction, and with exact line interpolations of $Q_1$ and $Q_{510}$.
\item The eliminant is the residual resultant of the margin conditions on the toric variety of the model (Conjecture~\ref{conj:residual}). As a generic scaling of the model tends to the uniform one, $1{,}946$ of its $2{,}457$ critical points escape, along the vectors $-\lambda$ of the box types, and the other $511$ converge to the critical points of the uniform model (Computation~\ref{prop:seed}).
\end{itemize}

\section{The boundary forms}\label{sec:forms}

Levels are $1,2,3$ on each axis, and $R^c$ is the complement of $R\subseteq\{1,2,3\}$. A vector $\lambda\in\Z^{27}$ is \emph{log-linear} if $\lambda_{ijk}=\alpha_{ij}+\beta_{ik}+\gamma_{jk}$, or equivalently, if the linear form $\lambda\cdot n$ is a linear combination of two-way margins. The indicator of a box $R\times C\times K$ is log-linear exactly when one of $R,C,K$ is $\{1,2,3\}$. The identities
\begin{align*}
\one_R\one_C\one_K+(1-\one_R)(1-\one_C)(1-\one_K)&=1-\one_R-\one_C-\one_K+\one_R\one_C+\one_R\one_K+\one_C\one_K,\\
\one_R\one_C\one_K-\one_R(1-\one_C)(1-\one_K)&=\one_R(\one_C+\one_K-1)
\end{align*}
show that a box together with its complementary box, and a box minus the box that shares one side and complements the other two, are log-linear. These give the forms of Table~\ref{tab:forms}. The group $G_{111}$ of order $48$ generated by the swaps of levels $2$ and $3$ on each axis and the permutations of the axes fixes the cell $111$, and the subscripts record the side lengths of the boxes in a representative containing $111$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{lllrr}
\toprule
form & representative & & orbit & exponent $e$\\
\midrule
$P_{113}$ & $n_{11+}$ & margin & $3$ & $169$\\
$P_{112}$ & $\bx11{12}+\bx{23}{23}3$ & box pair & $6$ & $17$\\
$P_{122}$ & $\bx1{12}{12}+\bx{23}33$ & box pair & $12$ & $17$\\
$P_{222}$ & $\bx{12}{12}{12}+n_{333}$ & box pair & $8$ & $1$\\
$P_{111}$ & $n_{111}+\bx{23}{23}{23}$ & box pair & $1$ & $1$\\
$T$ & see caption & staircase & $24$ & $1$\\
$B_{223}$ & $\bx{12}{12}{\cdot}$ & box & $12$ & $-6$\\
$B_{233}$ & $\bx{12}{\cdot}{\cdot}$ & slab & $6$ & $-29$\\
$N$ & $\bx{\cdot}{\cdot}{\cdot}$ & total & $1$ & $-17$\\
$D^+$ & $\bx{12}{12}{12}-\bx{12}33$ & difference & $24$ & $-4$\\
$D^-$ & $\bx{23}{23}{12}-\bx11{12}$ & difference & $6$ & $4$\\
\bottomrule
\end{tabular}
\caption{The forms whose powers make up the end coefficients of the eliminant of $p_{111}$, up to $G_{111}$. The staircase $T$ has coefficient vector $\lambda_{ijk}=[i+j\ge5]-[i>k]+[j+k\le3]$ (where $[P]\in\{0,1\}$ is the indicator of $P$), the sum over the cells $111,112,121,212,232,233,321,323,333$.}
\label{tab:forms}
\end{table}

Under the full symmetry group of the table (all level permutations and axis permutations), the box pairs $P_{112}$ and $P_{122}$ are the same unordered pair of boxes $\{1\times1\times2,\,2\times2\times1\}$, the pairs $P_{111}$ and $P_{222}$ are the pair $\{1\times1\times1,\,2\times2\times2\}$, and $D^\pm$ are the same difference. So there are eight types: the margin, the two box-pair types, the staircase, $B_{223}$, $B_{233}$, $N$, and $D$. Within each type, the absolute value of the exponent is the same, and the sign records whether the branch valuation $v_{111}=\eta\lambda_{111}$ (Section~\ref{sec:chi}) makes cell $111$ vanish ($+1$) or escape ($-1$).

\section{The end coefficients}\label{sec:ends}

\begin{conjecture}\label{conj:ends}
Up to sign,
\begin{align*}
c_{511}&=N^{17}\prod B_{233}^{29}\prod B_{223}^{6}\prod (D^+)^{4},\\
c_0&=\prod P_{113}^{169}\prod P_{112}^{17}\prod P_{122}^{17}\prod (D^-)^{4}\prod P_{222}\prod P_{111}\prod T,
\end{align*}
where each product runs over the $G_{111}$-orbit of the form in Table~\ref{tab:forms}.
\end{conjecture}

The degrees are $17+6\cdot29+12\cdot6+24\cdot4=359$ and $3\cdot169+6\cdot17+12\cdot17+6\cdot4+8+1+24=870$, so $\prod_i x_i=\pm c_0/c_{511}$ is homogeneous of degree $511$, as it must be.

\begin{remark}
We computed $E(x;n)$ exactly, over $\Q$, for $633$ integer tables: a generic base table and its one-cell perturbations, random tables, the $59$ tables $n_0+td$ with integer $0\le t\le60$, $t\neq31,33$, on a line through the table $n_0$ of Appendix~\ref{app:example} with direction $d\in\{0,1\}^{27}$ (the \emph{line of Section~\ref{sec:ends}}), and a scan of unit steps in every cell direction from a generic base. In every case $c_{511}$ and $c_0$ agree with Conjecture~\ref{conj:ends} after removal of the common numerical integer content of the specialized coefficients (as multivariate polynomials in $\Z[n]$, $c_0$ and $c_{511}$ are coprime and the content is $1$), with no remaining factor.
\end{remark}

\section{Escape along the coefficient vector}\label{sec:chi}

The critical points of the likelihood are the critical points of the master function
\[
\Phi_u=\prod_jp_j^{u_j}\Bigl(\sum_jp_j\Bigr)^{-N}
\]
on the very affine variety $X^\circ=X\setminus\{\sum_jp_j=0\}$, where $X$ is the dense torus of the projective toric variety of the model. By Huh~\cite{Huh}, their number is $\chi(X^\circ)=511$ for generic $u$. Let $\ell=\lambda\cdot n$ be a form of Table~\ref{tab:forms}, let $n_0$ be a generic table with $\ell(n_0)=0$, and follow the critical points along $n_0+s\,d$ with $\ell(d)=1$ as $s\to0$. Each branch is a Puiseux series $p(s)=s^{v}q(s)$ with $q(0)$ in the torus and $v$ log-linear, and the exponent of $\ell$ in $\prod_i x_i$ is the sum of $v_{111}$ over the branches.

For a log-linear $v$ with values in $\{-1,0,1\}$, write $U=\{v=-1\}$, $Z_0=\{v=0\}$, and $Z_+=\{v=1\}$. For a set $U$ of cells, let $\Sigma_U$ be the set of tables supported on $U$ in the torus of the model restricted to $U$ whose two-way margins all vanish, and let $f_0=\sum_{Z_0}p_j$.

\begin{definition}
The \emph{boundary stratum} of a nonconstant $v$ is
\[
Y_v=\bigl\{q:\ q|_U\in\Sigma_U,\ f_0(q)\neq0\bigr\}\big/(\Cs)^2,
\]
where $q$ ranges over the torus of the model and $(\Cs)^2$ is generated by the total scaling and by $v$.
\end{definition}

If $U=\emptyset$, $v\ge0$, and $Z_0$ spans a facet of the marginal cone, then $Y_v$ is the very affine variety of the model with structural zeros on $Z_+$, and $|\chi(Y_v)|$ is its maximum likelihood degree~\cite{Huh}.

\begin{conjecture}\label{conj:chi}
For every form $\ell=\lambda\cdot n$ of Table~\ref{tab:forms} other than $N$, the escaping branches on $\ell=0$ have $v=\eta\lambda$, where $\eta=1$ for the margins, the box pairs, and the staircase and $\eta=-1$ for the boxes $B$ and the differences. Their number, counted with multiplicity, is $|\chi(Y_{\eta\lambda})|$, and
\[
e_\ell=\eta\lambda_{111}\,|\chi(Y_{\eta\lambda})|.
\]
For $N$, every escaping branch has $v=-k\one$ with $k\ge1$, and $e_N=-|\chi(\Sigma/\Cs)|$, where $\Sigma=\Sigma_{\text{all cells}}$.
\end{conjecture}

The Euler characteristics are as follows.

\subsection*{Facets} For the margins, the box pairs, and the staircase, $Y_\lambda$ is the model with structural zeros on the support of $\lambda$. Its maximum likelihood degree is $169$ for $P_{113}$ (the cells $11k$ removed), $17$ for both box-pair types $P_{112}$ and $P_{122}$, and $1$ for $P_{222}$, $P_{111}$, and $T$.

\subsection*{The slab} Let $U=\{i\le2\}$. A table in $\Sigma_U$ has $p_{2jk}=-p_{1jk}$, and $M=(p_{1jk})$ is a $3\times3$ matrix with nonzero entries and zero row and column sums, that is, a nowhere-zero flow on $K_{3,3}$. So $\Sigma_U/\Cs$ is the complement of the nine coordinate hyperplanes in $\PP^3$, the projectivized flow space of $K_{3,3}$. The flow polynomial of $K_{3,3}$ is $(r-1)(r-2)(r^2-6r+10)$, and therefore $\chi(\Sigma_U/\Cs)=-5$. The cells of $Z_0$ form the slice $i=3$, with $p_{3jk}=\alpha_j\beta_kM_{jk}$, so the fiber of $Y$ over $[M]$ is $\{([\alpha],[\beta]):\alpha^\top M\beta\neq0\}$ in a product of two-dimensional tori. Projecting to $[\alpha]$, its Euler characteristic is that of the complement of the three coordinate lines and the three lines $(M^\top\alpha)_k=0$ in $\PP^2$. Since $\one^\top M=0$, these three lines meet at $(1:1:1)$, so the complement has Euler characteristic $5$, unless $M$ has rank one, in which case it is $1$. The rank-one flows $gh^\top$ with $\sum g=\sum h=0$ form a set of Euler characteristic $1$. Hence
\[
\chi(Y_{-\lambda})=5\,(-5-1)+1=-29.
\]

\subsection*{The box and the differences} By the same construction, $|\chi(Y)|=6$ for $B_{223}$, where $\Sigma_U$ consists of the tables $p_{ijk}=(-1)^{i+j}m_k$ with $\sum_km_k=0$, and $|\chi(Y)|=4$ for $D^\pm$, where $\Sigma_U$ is the single alternating $2\times2\times2$ table up to scale.

\subsection*{The total} Every table in $\Sigma$ has singular slices. If the interaction matrix $(a_{ij})$ has rank two, then $p_{ijk}=\gamma_k\Gamma_{ij}$ with $\Gamma$ a zero-margin matrix of rank two and $\sum\gamma_k=0$; otherwise $p_{ijk}=b_{ik}c_{jk}$ with the columns of $(b_{ik})$ and $(c_{jk})$ summing to zero and $\sum_kb_{ik}c_{jk}=0$. Write $\Sigma_a$ for the closure of the first family and $\Sigma_b$ for the second. They meet along the tables $\alpha_i\beta_j\gamma_k$ with $\sum\alpha=\sum\beta=\sum\gamma=0$. Over a finite field with $r$ elements, the numbers of points of $\Sigma_a/\Cs$, $\Sigma_b/\Cs$, and $(\Sigma_a\cap\Sigma_b)/\Cs$ are
\[
(r-2)^2(r^2-6r+10),\qquad(r-2)^2(2r^2-13r+22),\qquad(r-2)^3,
\]
so that $\Sigma/\Cs$ has $(r-2)^2(3r^2-20r+34)$ points and Euler characteristic $5+11-(-1)=17$. Numerically, exactly sixteen branches escape on $N=0$. Five converge to points of $\Sigma_a$ and ten to points of $\Sigma_b$, all fifteen off $\Sigma_a\cap\Sigma_b$ and each with $v=-\one$. The remaining one converges to a point of $\Sigma_a\cap\Sigma_b$ with $v=-2\one$, so it contributes $2$ to the exponent.

For $2\times J\times K$ tables, $\Sigma/\Cs$ is the projectivized flow space of $K_{J,K}$ minus its coordinate hyperplanes, so the prediction for the total is the beta invariant of the graphic matroid of $K_{J,K}$; for $J=3$ and $K=2,3,4$ this is $1,5,13$.

\begin{proposition}\label{prop:facet}
Let $\ell=\lambda\cdot n$ with $\lambda\in\{0,1\}^{27}$ log-linear, and suppose that $Z_0=\{\lambda=0\}$ spans a facet of the marginal cone. Suppose that for a generic table on $\ell=0$ the critical points of the facet model are nondegenerate and that the escaping branches have integer valuations. Then the number of branches that escape with $v=\lambda$ is the maximum likelihood degree of the facet model, and every escaping branch with $\min v=0$ has $v=\lambda$.
\end{proposition}

\begin{proof}
Write $b=An$ for the margins and $b(s)=b_0+sb_1$. If $\min v=0$, then at order $s^0$ the equation $Ap=b$ gives $A_{Z}q_{Z}(0)=b_0$ for $Z=\{v=0\}$, so $b_0$ lies in the span of $A_{Z}$; since $b_0$ is generic on $\ell=0$, $Z$ is the facet $Z_0$ and $v=c\lambda$ with $c$ a positive integer. If $c>1$, then at order $s^1$ the vector $b_1$ lies in the image of the Jacobian of the facet model, which is contained in the span of $A_{Z_0}$; writing $\lambda=A^\top\tilde\lambda$, every $y\in\operatorname{im}(A_{Z_0})$ satisfies $\tilde\lambda\cdot y=0$, whereas $\tilde\lambda\cdot b_1=\lambda\cdot d=1$, so $c=1$. Thus $q_{Z_0}(0)$ is a critical point of the facet model with margins $b_0$. Conversely, in the coordinates $(q_{Z_0},s)$ the system is block triangular, with the Jacobian of the facet model invertible at a nondegenerate critical point and a linear equation for the leading coefficients of the vanishing cells, so each critical point lifts to exactly one branch by the implicit function theorem.
\end{proof}

\begin{remark}
For the box types, the order-$s^{-1}$ equations force $q|_U\in\Sigma_U$, where the face polynomial $\sum_Up_j$ is singular in the torus. The order-$s^0$ equations, read modulo the tangent space of $\Sigma_U$, are the critical equations of the restriction of $\Phi_{u}$ to $Y_{-\lambda}$, which descends to the quotient by $(\Cs)^2$ because $\ell(u)=0$. They determine the limit only up to the scaling $(q_U,\epsilon,q_{Z_+})\mapsto(\mu q_U,\epsilon/\mu,\mu^{-1}q_{Z_+})$, with $q_{Z_0}$ fixed, where $\epsilon$ is the first-order correction of $\log q_U$; the scale is fixed at order $s^1$ by the $\lambda$-component $\tfrac12\sum_Uq_j\epsilon_j^2-\sum_{Z_+}q_j=\ell(d)=1$, which does not depend on the direction $d$.
\end{remark}

\begin{proposition}\label{prop:morsebott}
Let $U$ be a box with a side of length two, as for $B_{223}$, $B_{233}$, and $D^\pm$, and let $\mathcal K$ be the space of tables on $U$ with vanishing two-way margins. Then $\Sigma_U=\mathcal K\cap(\Cs)^U$, so $\Sigma_U$ is smooth, and at every $q\in\Sigma_U$ the kernel of the Hessian form $\mathcal H_q(\xi,\xi^\prime)=\sum_{j\in U}q_j\xi_j\xi^\prime_j$ on log-linear vectors equals the logarithmic tangent space $T_q\Sigma_U$. In particular, $\mathcal H_q$ is nondegenerate on the normal space of $\Sigma_U$, and the reduction modulo the tangent space in the preceding remark is exact.
\end{proposition}

\begin{proof}
Index the side of length two by $i\in\{1,2\}$. A table $w\in\mathcal K$ has $w_{2jk}=-w_{1jk}$, and $W=(w_{1jk})$ has zero row and column sums; conversely, every such table with nonzero entries lies in the model ($a_{1j}=1$, $a_{2j}=-1$, $b=1$, $c=W$). So $\Sigma_U=\mathcal K\cap(\Cs)^U$, an open subset of a linear space, and $T_q\Sigma_U=\operatorname{diag}(q)^{-1}\mathcal K$. For $q\in\Sigma_U$ and $w\in\mathcal K$, $(\operatorname{diag}(q)^{-1}w)_{ijk}=W_{jk}/q_{1jk}$ depends only on $(j,k)$, so $\operatorname{diag}(q)^{-1}\mathcal K$ consists of log-linear vectors. A log-linear $\xi$ lies in the kernel of $\mathcal H_q$ if and only if $\sum_{j\in U}q_j\xi_j\xi^\prime_j=0$ for every log-linear $\xi^\prime$, that is, if and only if $\operatorname{diag}(q)\,\xi$ has vanishing two-way margins. Hence $\ker\mathcal H_q=\operatorname{diag}(q)^{-1}\mathcal K=T_q\Sigma_U$.
\end{proof}

For the total $N$, the conclusion fails: $\Sigma$ is reducible, and its two components meet along the locus that carries the junction branch with $v=-2\one$ described above.

\begin{remark}
We tracked all $511$ critical points to each hyperplane, for $s$ down to $10^{-8}$, and in every case the escaping branches, their valuations, and the sums of $v_{111}$ are as in Conjecture~\ref{conj:chi}. For a generic scaling $\tau$ of the model (Section~\ref{sec:residual}), the boxes and differences do not change the number of critical points on their hyperplanes, while the facets do. For $3\times3\times2$ tables and the uniform scaling, the slab and the box $B_{222}$ change the maximum likelihood degree $31$ by $1$ and $2$, the values of $|\chi(Y)|$.
\end{remark}

\section{Completeness}\label{sec:complete}

\begin{computation}\label{prop:complete}
Let $v\in\{-1,0,1\}^{27}$ be log-linear and nonconstant. Suppose that the only log-linear vectors that are constant on $U$ and constant on $Z_0$ are the combinations of $\one$ and $v$, and that if $U\neq\emptyset$ no line of the table meets $U$ in exactly one cell. Then, up to all symmetries of the table, $v$ belongs to one of $19$ classes. The $4$ classes with $U=\emptyset$ are the margin, the two box-pair types, and the staircase. Among the $15$ classes with $U\neq\emptyset$, the hyperplanes $v\cdot n=0$ of exactly three, those of $B_{223}$, $B_{233}$, and $D$, change the number of critical points.
\end{computation}

The first hypothesis is necessary for $\chi(Y_v)\neq0$: otherwise a torus of dimension at least one acts freely on $Y_v$. The second is necessary for $\Sigma_U\neq\emptyset$. This is a finite computation: there are $20{,}906{,}319$ log-linear vectors in $\{-1,0,1\}^{27}$, and the numbers of critical points on the hyperplanes are computed modulo a prime. The constant vector $v=-\one$ of the total $N$ is the separate case $Z_0=\emptyset$ treated in Section~\ref{sec:chi}. Thus, among forms with coefficients in $\{-1,0,1\}$, and assuming that escaping branches move along $\pm\lambda$ as in Conjecture~\ref{conj:chi}, the hyperplanes on which the number of critical points drops are precisely those of the eight types of Section~\ref{sec:forms}: the four facet types, $B_{223}$, $B_{233}$, $D$, and $N$.

\section{The middle coefficients and recursion}\label{sec:middle}

Write $\mathcal L_+$ for the $60$ forms of Table~\ref{tab:forms} with $e_\ell>0$ and $\mathcal L_-$ for the $43$ forms with $e_\ell<0$.

\begin{proposition}\label{prop:newton}
Assume Conjecture~\ref{conj:ends}, that on each hyperplane of Table~\ref{tab:forms} the escaping branches are as in Conjecture~\ref{conj:chi} at a generic point of the hyperplane and for a generic direction, and that for $N$ the valuations are $-2$ once and $-1$ fifteen times. Then $c_k(n)$ is divisible by
\[
F_k(n)=\prod_{\ell\in\mathcal L_+}\ell^{\max(0,\,e_\ell-k)}\ \prod_{\ell\in\mathcal L_-\setminus\{N\}}\ell^{\max(0,\,|e_\ell|-(511-k))}\cdot N^{o(k)},
\]
where $o(511)=17$ and $o(k)=\max(0,\,16-(511-k))$ for $k<511$.
\end{proposition}

\begin{proof}
Since $\ell$ is linear and irreducible, it suffices to bound the order in $s$ of $c_k(n_0+sd)$ for generic $n_0$ on $\ell=0$ and generic $d$. Up to sign, $c_k=c_{511}\,\sigma_{511-k}(x_1,\dots,x_{511})$, where $\sigma_j$ is the $j$th elementary symmetric function. If $e_\ell>0$, then $c_{511}$ has order $0$, $e_\ell$ roots have order $1$, and the others have order $0$, so every product of $511-k$ roots has order at least $e_\ell-k$. If $e_\ell<0$, then $c_{511}$ has order $|e_\ell|$ and $|e_\ell|$ roots have order $-1$, so each product of $511-k$ roots has order at least $-\min(511-k,|e_\ell|)$. For $N$, the most negative sum of $511-k$ valuations is $-2-\min(510-k,15)$ for $k<511$.
\end{proof}

\begin{remark}
Write $c_k(n)=F_k(n)Q_k(n)$. On $40$ exact eliminants, the order of every form in every $c_k$ for which the bound is positive equals the bound, including the profile $17,15,14,\dots,1$ of $N$. The forced factor $F_k$ accounts for the whole of $c_0$ and $c_{511}$, for $c_1$ up to a cofactor $Q_1$ of degree $59$, and for $c_{510}$ up to a cofactor $Q_{510}$ of degree $45$, but $F_k=1$ for $169\le k\le482$.
\end{remark}

\begin{conjecture}\label{conj:restrict}
Let $\ell$ be a form of Table~\ref{tab:forms} other than $N$ and let $n_0$ be generic with $\ell(n_0)=0$. As $\ell\to0$ along $n_0+\ell d$ with $\ell(d)=1$,
\[
E(x;n_0+\ell d)\sim \frac{1}{\Delta_\ell(n_0)}\,E_{\mathrm{surv}}(x;n_0)\cdot\begin{cases}\ell^{\,e_\ell}\,E_\ell(x/\ell;n_0),&e_\ell>0,\\ E_\ell(\ell x;n_0),&e_\ell<0,\end{cases}
\]
where $E_{\mathrm{surv}}$, of degree $511-|e_\ell|$, has the surviving roots; $E_\ell$, of degree $|e_\ell|$, is the eliminant of an explicit problem on the stratum that depends only on $n_0$; and $\Delta_\ell(n_0)$ is the collision discriminant shared by the inner end coefficient of $E_\ell$ and the adjacent end coefficient of $E_{\mathrm{surv}}$. In particular, the product of the $511-|e_\ell|$ surviving roots on $\ell(n_0)=0$ is
\[
\prod_{i=1}^{511-|e_\ell|}x_i^{\mathrm{surv}}(n_0)=\pm\frac{\prod_{f\in\mathcal L_+\setminus\{\ell\}}f(n_0)^{e_f}}{\prod_{f\in\mathcal L_-\setminus\{\ell\}}f(n_0)^{|e_f|}}\cdot\frac{\operatorname{lead}(E_\ell)(n_0)}{E_\ell(0;n_0)}.
\]
\end{conjecture}

For the margin $P_{113}$, $E_\ell$ is the eliminant of the share $\rho=q_{111}/(q_{111}+q_{112}+q_{113})$ of the cell $111$ in its line, over the $169$ critical points of the facet model with the margins of $n_0$; the fitted cells of the line sum to $\ell$, so the small roots are $x\sim\ell\rho$. Moreover, $1/\rho=1+q_{112}/q_{111}+q_{113}/q_{111}$, and in the gauge $b_{1k}=b_{i1}=c_{j1}=1$ of the parametrization $p_{ijk}=a_{ij}b_{ik}c_{jk}$, these two ratios are parameters of the model, so $1/\rho$ is a linear function of the parameters of the facet model.

For the slab $B_{233}$, write $q_{1jk}=M_{jk}$ and $q_{2jk}=-M_{jk}$ for the limit on $U$, as in Section~\ref{sec:chi}, and $q_{3jk}=\alpha_j\beta_kM_{jk}$ on $Z_0$. Under Conjecture~\ref{conj:chi}, the $29$ limits are the critical points of
\[
\Phi=\prod_{j,k}M_{jk}^{\,n_{+jk}}\prod_j\alpha_j^{\,n_{3j+}}\prod_k\beta_k^{\,n_{3+k}}\Bigl(\sum_{j,k}\alpha_j\beta_kM_{jk}\Bigr)^{-N}
\]
on the product of the flow space of $K_{3,3}$ and two tori, modulo the scalings of $M$, $\alpha$, and $\beta$, which leave $\Phi$ invariant on $\ell=0$. This is a system in $7$ unknowns. At each critical point, with $q_{3jk}$ normalized to have the margins of $n_0$, the first-order corrections $\epsilon_{ijk}$ ($i\le2$) of $\log p_{ijk}$ solve a linear system of rank $10$ (the two-way margins at order $s^0$), and the large roots are $x\sim\omega/\ell$ with
\[
\omega=M_{11}\cdot\tfrac12\sum_{j,k}M_{jk}\bigl(\epsilon_{1jk}^2-\epsilon_{2jk}^2\bigr),
\]
which does not depend on the choice of the solution $\epsilon$ or on the scale of $M$.

\begin{remark}\label{rem:slabmargin}
Along the line of tables of Section~\ref{sec:ends}, the trace of $\omega$ agrees with
\[
-\frac{Q_{510}(n_0)}{N(n_0)^2\prod_{f\in\mathcal L_-\setminus\{\ell,N\}}f(n_0)}
\]
to at least $49$ significant digits at the $4$ isolated nondegenerate $B_{233}$ intersection points, and the trace of $1/\rho$ over the exact degree-$169$ eliminant equals $Q_1(n_0)/\prod_{f\in\mathcal L_+\setminus\{\ell\}}f(n_0)$ exactly over $\Q$ at the $2$ isolated nondegenerate $P_{113}$ intersection points. The roots of $E_\ell$ also agree with the rescaled roots of $E$ computed by continuation, and the surviving-root product formula agrees with the product of the $342$ tracked surviving roots on $P_{113}=0$ (relative error $7.8\times10^{-8}$) and of the $482$ tracked surviving roots on $B_{233}=0$ (relative error $1.5\times10^{-8}$).
\end{remark}

For the $33$ facets of exponent one, $E_\ell$ and $\Delta_\ell$ have an explicit closed form.

\begin{proposition}\label{prop:rational}
Let $\ell=\lambda\cdot n$ be one of the $33$ forms in the orbits of $P_{111}$, $P_{222}$, and $T$, so that $e_\ell=1$ and $|\operatorname{supp}(\lambda)|=9$. On $\ell(n_0)=0$:
\begin{enumerate}
\item The two-way margin equations on the $18$ cells outside $\operatorname{supp}(\lambda)$ have rank $18$ and are unimodular over $\Z$, so the unique critical point of the facet model has off-support coordinates $p_c(n_0)=\ell_c(n_0)$ given by explicit linear forms in $n_0$ with coefficients in $\{-1,0,1\}$.
\item The ratios of the $9$ cells $c\in\operatorname{supp}(\lambda)$ in the torus of the model are squarefree monomials $\mathcal M_{\ell,c}(n_0)$ in the $18$ forms $\ell_c(n_0)$, of degree $6$ for $P_{111}$ and $P_{222}$ and degree $7$ for $T$, with $\mathcal M_{\ell,111}(n_0)$ the product of the forms in $\mathcal L_+\setminus\{\ell\}$ that share a codimension-two face with $\ell$. The boundary eliminant of $\rho=p_{111}/\ell(p)$ is
\[
E_\ell(\rho;n_0)=\Delta_\ell(n_0)\,\rho-\mathcal M_{\ell,111}(n_0),\qquad \Delta_\ell(n_0)=\sum_{c\in\operatorname{supp}(\lambda)}\mathcal M_{\ell,c}(n_0).
\]
\item Under Conjecture~\ref{conj:restrict} and the normalization $c_{511}>0$ on positive tables (so that $c_0=-F_0$, i.e., $Q_0=-1$), the degree-$59$ cofactor $Q_1(n)$ satisfies
\[
Q_1(n)\equiv \Delta_\ell(n)\prod_{\substack{f\in\mathcal L_+\setminus\{\ell\}\\ f\nmid \mathcal M_{\ell,111}(n)}}f(n)\pmod{\ell(n)}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
For a representative of each of $P_{111}$, $P_{222}$, and $T$, direct Gaussian elimination over $\Z$ on the $27\times18$ off-support margin matrix shows that its invariant factors are all $1$, giving~(1). Since $\ker A_{\mathrm{off}}=0$ and the facet has codimension one in the $19$-dimensional exponent lattice of the model, the difference of exponent vectors of any two cells $c,c'\in\operatorname{supp}(\lambda)$ lies in the integer row span of the $18$ off-support exponent vectors; clearing the common negative exponents yields monomials in the $\ell_c(n_0)$, which by inspection of the three representatives are squarefree of the stated degrees and factorization of $\mathcal M_{\ell,111}(n_0)$, giving~(2). Taking the coefficient of $x^1$ in Conjecture~\ref{conj:restrict} gives $c_1(n_0)=E_{\mathrm{surv}}(0;n_0)$, while matching $c_0$ gives $-F_0(n_0+\ell d)/\ell=-\bigl(\mathcal M_{\ell,111}(n_0)/\Delta_\ell(n_0)\bigr)E_{\mathrm{surv}}(0;n_0)$, which yields~(3).
\end{proof}

Part~(2) matches the exact eliminants, and part~(3) holds on all $183$ exclusive-prime checks (tables with $\ell(n)\equiv0\pmod{\pi}$ for a prime $\pi$ that divides no other boundary form) across $80$ exact eliminants and at all $23$ intersection points of the line of Section~\ref{sec:ends} with hyperplanes of types $P_{222}$ and $T$.

We next solve the boundary problems on $N=0$ and on the $30$ difference hyperplanes $D^\pm=0$ in closed form. On $N(n_0)=0$, define the three bordered independence determinants of the two-way margin matrices of $n_0$,
\[
\Psi_{12}(n_0)=-\det\begin{pmatrix}n_{11+}&n_{12+}&n_{1++}\\ n_{21+}&n_{22+}&n_{2++}\\ n_{+1+}&n_{+2+}&0\end{pmatrix},
\]
equal to $n_{2++}n_{+2+}n_{11+}-n_{2++}n_{+1+}n_{12+}-n_{1++}n_{+2+}n_{21+}+n_{1++}n_{+1+}n_{22+}$, and $\Psi_{13}(n_0)$ and $\Psi_{23}(n_0)$ analogously for the $(1,3)$- and $(2,3)$-margins.

\begin{proposition}\label{prop:junction}
Let $n_0$ be generic with $N(n_0)=0$, suppose that exactly one branch on $N=0$ has valuation $-2$, and follow it along $n_0+sd$ with $N(d)=1$ as $p(s)=s^{-2}p^{(-2)}+s^{-1}p^{(-1)}+p^{(0)}+s\,p^{(1)}+O(s^2)$, converging to $\Sigma_a\cap\Sigma_b$.
\begin{enumerate}
\item The leading table $p^{(-2)}_{ijk}=\alpha_i\beta_j\gamma_k$ is proportional to the rank-one table of one-way margins $n_{i++}n_{+j+}n_{++k}$, and
\[
p^{(-2)}_{111}(n_0)=-\frac{\Psi_{12}(n_0)\,\Psi_{13}(n_0)\,\Psi_{23}(n_0)}{n_{2++}\,n_{3++}\,n_{+2+}\,n_{+3+}\,n_{++2}\,n_{++3}}.
\]
\item If the remaining $15$ escaping branches on $N=0$ have valuation $-1$ and $c_{511}$ is as in Conjecture~\ref{conj:ends}, then the degree-$45$ cofactor $Q_{510}(n)$ satisfies
\[
Q_{510}(n)\equiv \Psi_{12}(n)\,\Psi_{13}(n)\,\Psi_{23}(n)\prod_{f\in D^+}f(n)\prod_{f\in B_{223}}f(n)\pmod{N(n)}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Write $p_{ijk}(s)=s^{-2}\alpha_i\beta_j\gamma_k\exp\bigl(s\delta^{(1)}_{ijk}+\tfrac12s^2\delta^{(2)}_{ijk}+\tfrac16s^3\delta^{(3)}_{ijk}+O(s^4)\bigr)$ with $\delta^{(m)}$ log-linear. At order $s^{-2}$, $\sum\alpha_i=\sum\beta_j=\sum\gamma_k=0$. At order $s^{-1}$ the two-way margins of $\alpha_i\beta_j\gamma_k\delta^{(1)}_{ijk}$ vanish; writing $\tilde\alpha=\alpha\times(1,1,1)=(\alpha_2-\alpha_3,\alpha_3-\alpha_1,\alpha_1-\alpha_2)$, and similarly $\tilde\beta$ and $\tilde\gamma$, the general log-linear solution modulo the logarithmic tangent space at $p^{(-2)}$ of the rank-one locus $\Sigma_a\cap\Sigma_b$ is $\delta^{(1)}_{ijk}=a_1\tilde\alpha_i\tilde\beta_j+a_2\tilde\alpha_i\tilde\gamma_k+a_3\tilde\beta_j\tilde\gamma_k$ for $a_1,a_2,a_3\in\C$. At order $s^0$, summing the two-way margins of $p^{(0)}$ over one axis annihilates the $\gamma$-, $\beta$-, or $\alpha$-sum of $\delta^{(1)}$ and $\delta^{(2)}$ and gives $\alpha_i=\mu_1 n_{i++}$, $\beta_j=\mu_2 n_{+j+}$, and $\gamma_k=\mu_3 n_{++k}$. Pairing the $(1,2)$-margin of $p^{(0)}$ with $\tilde\alpha_i\tilde\beta_j$ annihilates $\delta^{(2)}$ and gives
\[
-81\,\mu_1^2\mu_2^2\mu_3^3\,a_2a_3\prod_{i=1}^3n_{i++}\prod_{j=1}^3n_{+j+}\prod_{k=1}^3n_{++k}=\Psi_{12}(n_0),
\]
since $\sum_i \alpha_i\tilde\alpha_i^2=-9\alpha_1\alpha_2\alpha_3$ (and analogously for the other two axes), where $\Pi$ is the product of the nine one-way margins,
\[
-81\,\mu_1^2\mu_2^3\mu_3^2\,a_1a_3\,\Pi=\Psi_{13}(n_0),\qquad -81\,\mu_1^3\mu_2^2\mu_3^2\,a_1a_2\,\Pi=\Psi_{23}(n_0).
\]
At order $s^1$, the total-sum equation $\sum_{i,j,k}p^{(1)}_{ijk}=1$ kills $\delta^{(2)}$ and $\delta^{(3)}$ and all unmixed cubes in $(\delta^{(1)})^3$, leaving
\[
1=\frac16\sum_{i,j,k}\alpha_i\beta_j\gamma_k\bigl(\delta^{(1)}_{ijk}\bigr)^3=-729\,\mu_1^3\mu_2^3\mu_3^3\,a_1a_2a_3\prod_{i=1}^3n_{i++}\prod_{j=1}^3n_{+j+}\prod_{k=1}^3n_{++k}.
\]
Since $(-81)^3/(-729)^2=-1$, dividing the product of the three order-$s^0$ equations by the square of the order-$s^1$ equation gives $-\mu_1\mu_2\mu_3\Pi=\Psi_{12}\Psi_{13}\Psi_{23}$, and multiplying by $n_{1++}n_{+1+}n_{++1}$ gives~(1). Since $-c_{510}/c_{511}$ is the sum of the roots and the valuation-two branch dominates the $15$ valuation-one branches as $s\to0$, multiplying~(1) by $-c_{511}/(N^2F_{510})$, which on $N=0$ is $-\prod_{f\in\mathcal L_-\setminus\{N\}}f$ up to the integer content, cancels the six one-way margins $n_{2++},n_{3++},n_{+2+},n_{+3+},n_{++2},n_{++3}$ (which coincide on $N=0$ with $-\bx{12}\cdot\cdot$, $-\bx{13}\cdot\cdot$, and their $j$- and $k$-axis counterparts, each to the power $29-28=1$) and yields~(2).
\end{proof}

Proposition~\ref{prop:junction}(2) holds identically over $\Q$ at the $N=0$ point of the line of Section~\ref{sec:ends}, on all $8$ coordinate rays in $\{2,3\}^3$, and on all $62$ exclusive-prime checks across $168$ exact eliminants.

\begin{proposition}\label{prop:diff}
Let $\ell=\bx{12}{12}{12}-\bx{12}33\in D^+$, with $U=\{1,2\}^3$, $Z_+=\{133,233\}$, and $Z_0$ the remaining $17$ cells, and let $n_0$ be generic with $\ell(n_0)=0$. Define the linear forms
\[
\begin{gathered}
L_0=\bx1{13}3-\bx{23}23,\quad L_1=n_{+23},\quad L_2=\bx13{13}-\bx{23}32,\quad L_3=n_{+32},\\
L_4=n_{2+3},\quad L_5=n_{23+},\quad L_6=n_{311}+\bx{12}33-n_{322}-n_{323}-n_{332},\quad L_7=n_{3+2},\\
L_8=\bx3{12}3-\bx{12}33,\quad L_9=n_{32+},\quad L_{10}=\bx33{12}-\bx{12}33,\quad L_{11}=n_{+33}.
\end{gathered}
\]
\begin{enumerate}
\item On $U$, the zero-margin table is unique up to scale, $q_{ijk}=\omega(-1)^{i+j+k+1}$, so that $\omega=q_{111}$. Modulo the margins of the tables $q|_U\,\epsilon$ with $\epsilon$ log-linear, which span a space of dimension $6$, the order-$s^0$ margin equations consist of $\ell(n_0)=0$ and the twelve equations
\[
\begin{gathered}
q_{113}=L_0+q_{223}+y_1,\quad q_{123}=L_1-q_{223}-y_1,\quad q_{213}=L_4-q_{223},\quad q_{313}=L_8-y_1,\\
q_{131}=L_2+q_{232}+y_2,\quad q_{132}=L_3-q_{232}-y_2,\quad q_{231}=L_5-q_{232},\quad q_{331}=L_{10}-y_2,\\
q_{311}=L_6+y_1+y_2+q_{322},\quad q_{312}=L_7-y_2-q_{322},\quad q_{321}=L_9-y_1-q_{322},\quad q_{333}=L_{11},
\end{gathered}
\]
where $y_1=q_{323}$ and $y_2=q_{332}$.
\item The binomials of the model on the boxes $\{1,2\}\times\{1,2\}\times\{1,3\}$, $\{1,2\}\times\{1,3\}\times\{1,2\}$, and $\{2,3\}\times\{1,2\}\times\{1,2\}$ reduce to $q_{113}q_{223}=q_{123}q_{213}$, $q_{131}q_{232}=q_{132}q_{231}$, and $q_{311}q_{322}=q_{312}q_{321}$, that is,
\[
\begin{gathered}
(L_0+L_1+L_4)(q_{223}+y_1)=L_1L_4+(L_0+L_1)y_1,\\ (L_2+L_3+L_5)(q_{232}+y_2)=L_3L_5+(L_2+L_3)y_2,\\
(L_6+L_7+L_9)\,q_{322}=(L_7-y_2)(L_9-y_1).
\end{gathered}
\]
After these substitutions, every binomial of the model on $Z_0\cup U$ vanishes modulo the decoupled pair of quadratics
\begin{align*}
g_1(y_1)&=(y_1+L_0+L_4)(y_1+L_6+L_7)y_1+(L_1-y_1)(L_8-y_1)(L_9-y_1),\\
g_2(y_2)&=(y_2+L_2+L_5)(y_2+L_6+L_9)y_2+(L_3-y_2)(L_{10}-y_2)(L_7-y_2),
\end{align*}
in which the cubic terms cancel, and $g_1$ and $g_2$ divide the binomials of the boxes $\{1,3\}\times\{1,2\}\times\{1,3\}$ and $\{1,3\}\times\{1,3\}\times\{1,2\}$.
\item For each of the $4=2\times2$ roots $(y_1,y_2)$, the scale $\omega=q_{111}$ is fixed at order $s^1$ by
\[
\omega(y_1,y_2)=2(W_1W_{23}+W_2W_{13}+W_3W_{12})-\bigl(\Xi_{133}+\Xi_{233}\bigr),
\]
where, with the residual margins $\bar n^{12}_{ij}=n_{ij+}-q_{ij3}$, $\bar n^{13}_{ik}=n_{i+k}-q_{i3k}$, and $\bar n^{23}_{jk}=n_{+jk}-q_{3jk}$ ($i,j,k\le2$), the Walsh coordinates are
\[
\begin{gathered}W_1=\tfrac14\textstyle\sum(-1)^{j+k}\bar n^{23}_{jk},\quad W_2=\tfrac14\sum(-1)^{i+k}\bar n^{13}_{ik},\quad W_3=\tfrac14\sum(-1)^{i+j}\bar n^{12}_{ij},\\ W_{12}=\tfrac14\textstyle\sum(-1)^{k-1}\bar n^{13}_{ik},\quad W_{13}=\tfrac14\sum(-1)^{j-1}\bar n^{12}_{ij},\quad W_{23}=\tfrac14\sum(-1)^{i-1}\bar n^{12}_{ij},\end{gathered}
\]
and
\[
\Xi_{133}=L_{11}\,\frac{q_{113}\,q_{131}\,q_{311}}{q_{313}\,q_{331}},\qquad \Xi_{233}=-L_{11}\,\frac{q_{213}\,q_{231}\,q_{311}}{q_{313}\,q_{331}}.
\]
\item For the corresponding form in $D^-$ obtained by permuting levels so that $111\in Z_+$, the four valuation-one roots have leading coefficients $p^{(1)}_{111}$ with $1/p^{(1)}_{111}=\omega(y_1,y_2)/\Xi_{133}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Since $U=\{1,2\}^3$ has $2\times2$ slices, every zero-margin table on $U$ is a multiple of $(-1)^{i+j+k}$, and the tangent space to the model at $(-1)^{i+j+k}$ on $U$ is spanned by the seven Walsh vectors $1,w_1,w_2,w_3,w_{12},w_{13},w_{23}$ with $w_a=(-1)^{\text{coordinate }a}$. Multiplied by $(-1)^{i+j+k}$, they become the Walsh tables other than the constant one, and the alternating table among them has zero margins, so their margins span a space of dimension $6$ and the quotient of the $19$-dimensional margin space has dimension $13$. Pairing with $\lambda$, which vanishes on $Z_0$ and on these margins, gives $\ell(n_0)=0$, and Gaussian elimination of the other $12$ conditions gives~(1). The three binomials of~(2) each contain four cells of $U$, whose values cancel, and substituting~(1) and these three relations into the remaining binomials gives the quadratics. Pairing the order-$s^1$ margin equation with $\lambda$ gives $\tfrac12\sum_{c\in U}q_c\epsilon_c^2-(q_{133}+q_{233})=1$, where $q_{i33}$ are the leading coefficients of the vanishing cells. The order-$s^0$ margin equations on $\{1,2\}^2$ determine the Walsh coordinates of $\omega\epsilon|_U$ from the residual margins, and expanding gives $\tfrac12\sum_{c\in U}(-1)^{i+j+k+1}(\omega\epsilon_c)^2=2(W_1W_{23}+W_2W_{13}+W_3W_{12})$. The binomials of the boxes $\{1,3\}^3$ and $\{2,3\}\times\{1,3\}\times\{1,3\}$ give $\omega q_{133}=\Xi_{133}$ and $\omega q_{233}=\Xi_{233}$, and multiplying the pairing by $\omega$ gives~(3). Under the permutation of~(4), the cell $111$ corresponds to $133$, so $p^{(1)}_{111}=q_{133}=\Xi_{133}/\omega$, which gives~(4).
\end{proof}

In the four-dimensional algebra $\Q[y_1]/(g_1)\otimes\Q[y_2]/(g_2)$, the exact rational trace $\operatorname{Tr}(\omega)$ agrees with $-Q_{510}(n_0)/\bigl(N(n_0)^2\prod_{f\in\mathcal L_-\setminus\{\ell,N\}}f(n_0)\bigr)$ at all $18$ distinct $D^+$ intersection points along the line of Section~\ref{sec:ends}, $\operatorname{Tr}(\omega/\Xi_{133})$ agrees with $Q_1(n_0)/\prod_{f\in\mathcal L_+\setminus\{\ell\}}f(n_0)$ at all $5$ distinct $D^-$ intersection points, and $\sigma_2(\omega/\Xi_{133})$ agrees with
\[
-Q_2(n_0)\Big/\prod_{f\in\mathcal L_+\setminus\{\ell\}}f(n_0)^{\min(2,e_f)}
\]
at both $D^-$ intersections along the coordinate ray of cell $122$.

We next solve the degree-$6$ boundary problem on $B_{223}$ and the degree-$17$ boundary problem on $P_{112}$ and $P_{122}$ in closed form.

\begin{proposition}\label{prop:b223}
Let $\ell=\bx{12}{12}\cdot\in B_{223}$, with $U=\{1,2\}^2\times\{1,2,3\}$, $Z_+=\emptyset$, and $Z_0$ the remaining $15$ cells ($i=3$ or $j=3$), and let $n_0$ be generic with $\ell(n_0)=0$.
\begin{enumerate}
\item On $U$, every zero-margin table has the form $p^{(-1)}_{ijk}=(-1)^{i+j}\mu_k$ with $\mu_1+\mu_2+\mu_3=0$. The two-way margin equations, together with the binomials of the model that link $Z_0$ to the limit $p^{(-1)}$ on $U$, express all $15$ coordinates $q_c$ ($c\in Z_0$) linearly in terms of the three corner coordinates $\zeta_k=q_{33k}$ ($k=1,2,3$), which satisfy $\zeta_1+\zeta_2+\zeta_3=n_{33+}$:
\[
q_{i3k}=\alpha_i\,(n_{+3k}-\zeta_k),\qquad q_{3jk}=\beta_j\,(n_{3+k}-\zeta_k),\qquad q_{33k}=\zeta_k,
\]
for $i,j\in\{1,2\}$, where $\alpha_i=n_{i3+}/(n_{13+}+n_{23+})$ and $\beta_j=n_{3j+}/(n_{31+}+n_{32+})$.
\item Summing the order-$s^0$ slice equations over $(i,j)\in\{1,2\}^2$ gives $\nu_k+\zeta_k=\theta\,\mu_k$ ($k=1,2,3$), where $\nu_k=n_{++k}-n_{+3k}-n_{3+k}$ and $\theta=\epsilon_{11k}-\epsilon_{12k}-\epsilon_{21k}+\epsilon_{22k}$ is independent of $k$, and the model binomials between $U$ and $Z_0$ reduce to
\[
(n_{+3k}-\zeta_k)(n_{3+k}-\zeta_k)=\kappa\,\zeta_k(\nu_k+\zeta_k)\qquad(k=1,2,3).
\]
Eliminating $\kappa$ by the equation for $k=1$ gives a common coefficient $n_{++1}\zeta_1-n_{+31}n_{3+1}$ for $\zeta_2^2$ and $\zeta_3^2$, so substituting $\zeta_3=n_{33+}-\zeta_1-\zeta_2$ and subtracting the $k=2$ and $k=3$ equations cancels $\zeta_2^2$ linearly, expressing $\zeta_2,\zeta_3\in\Q(\zeta_1)$ rationally and yielding an explicit univariate degree-$6$ polynomial $H_6(\zeta_1;n_0)$ after dividing out $\zeta_1+\nu_1$.
\item The order-$s^1$ Hessian on $U$ is invariant under the changes of $\epsilon$ that preserve the margins of $p^{(-1)}\epsilon$ on $U$ and determines $\omega=\mu_1$ in $\Q[\zeta_1]/(H_6(\zeta_1))$ as
\[
\omega(\zeta_1)=(\nu_1+\zeta_1)\Biggl(n_{11+}+\sum_{k=1}^3\frac{\phi_k(\zeta_k)\,\psi_k(\zeta_k)}{\nu_k+\zeta_k}\Biggr),
\]
where $\phi_k(\zeta_k)=n_{2+k}-\alpha_2(n_{+3k}-\zeta_k)$ and $\psi_k(\zeta_k)=n_{+2k}-\beta_2(n_{3+k}-\zeta_k)$.
\end{enumerate}
\end{proposition}

\begin{proof}
In slice $k$, the cross-ratio $q_{23k}p^{(-1)}_{11k}/(q_{13k}p^{(-1)}_{21k})=-q_{23k}/q_{13k}$ is independent of $k$, so summing over $k$ gives $q_{23k}/q_{13k}=n_{23+}/n_{13+}$ and similarly $q_{32k}/q_{31k}=n_{32+}/n_{31+}$; combining with $q_{13k}+q_{23k}+\zeta_k=n_{+3k}$ and $q_{31k}+q_{32k}+\zeta_k=n_{3+k}$ gives~(1). In slice $k$, $\sum_{i,j\in\{1,2\}}(-1)^{i+j}\mu_k\epsilon_{ijk}=\theta\mu_k$ equals $n_{++k}-(n_{+3k}+n_{3+k}-\zeta_k)=\nu_k+\zeta_k$, while the cross-ratio $\zeta_kp^{(-1)}_{11k}/(q_{13k}q_{31k})$ is independent of $k$, giving the three quadratics of~(2); at $\zeta_1=-\nu_1$ the resultant has the boundary root $\zeta_2=-\nu_2,\zeta_3=-\nu_3$ where $\mu_1=\mu_2=\mu_3=0$, and dividing by $\zeta_1+\nu_1$ leaves $H_6(\zeta_1;n_0)$ of degree $6$. For~(3), such a change has the form $\delta_k$ on $U$ with $\sum_k \mu_k\delta_k=0$, which shifts $\tfrac12\sum_k \mu_k\sum_{i,j\in\{1,2\}}(-1)^{i+j}\epsilon_{ijk}^2$ by $\theta\sum_k \mu_k\delta_k=0$; evaluating in the gauge in which the $(i,j)$-component of $\epsilon$ on $\{1,2\}^2$ is $\theta$ at $(1,1)$ and $0$ elsewhere, via the identity $(z+1+a+b)^2-(z+a)^2-(z+b)^2+z^2=2z+1+2a+2b+2ab$ and $\sum_{i,j\in\{1,2\}}n_{ij+}=0$, gives the formula for $\omega(\zeta_1)$.
\end{proof}

In $\Q[\zeta_1]/(H_6(\zeta_1))$, $\operatorname{Tr}(\omega)$ agrees with $-Q_{510}(n_0)/\bigl(N(n_0)^2\prod_{f\in\mathcal L_-\setminus\{\ell,N\}}f(n_0)\bigr)$ at all $9$ distinct $B_{223}$ intersection points along the line of Section~\ref{sec:ends}.

\begin{proposition}\label{prop:p112}
Let $\ell=\bx11{12}+\bx{23}{23}3\in P_{112}$, with $|\operatorname{supp}(\lambda)|=6$ and $|Z_0|=21$, and let $n_0$ be generic with $\ell(n_0)=0$. Define the linear forms
\[
\begin{gathered}
\Lambda_1=\bx1{12}1+\bx{23}3{23},\quad \Lambda_2=\bx1{12}2-\bx{23}32,\quad \Lambda_3=n_{131}-\bx{23}3{23},\\
\Lambda_4=n_{+32},\quad \Lambda_5=\bx{12}11+\bx3{23}{23},\quad \Lambda_6=\bx{12}12-\bx3{23}2,\\
\Lambda_7=n_{22+}-\Lambda_8,\quad \Lambda_8=n_{111}+\bx{23}{23}{23},\quad \Lambda_9=n_{23+},\quad \Lambda_{10}=n_{311}-\bx3{23}{23},\\
\Lambda_{11}=n_{3+2},\quad \Lambda_{12}=n_{32+},\quad \Lambda_{13}=n_{33+}.
\end{gathered}
\]
\begin{enumerate}
\item The two-way margin equations on $Z_0$ have rank $18$. In slice $k=3$, the four cells $\{2,3\}\times\{2,3\}\times\{3\}$ vanish and the remaining five cells are
\[
q_{113}=n_{11+},\qquad q_{123}=n_{+23},\qquad q_{133}=n_{+33},\qquad q_{213}=n_{2+3},\qquad q_{313}=n_{3+3}.
\]
In terms of $z_1=q_{232}$, $z_2=q_{322}$, $z_3=q_{332}$, $S_1=z_1+z_3$, and $S_2=z_2+z_3$, the other $16$ cells of $Z_0$ are
\[
\begin{gathered}
q_{121}=\Lambda_1-S_1,\quad q_{122}=\Lambda_2+S_1,\quad q_{131}=\Lambda_3+S_1,\quad q_{132}=\Lambda_4-S_1,\\
q_{211}=\Lambda_5-S_2,\quad q_{212}=\Lambda_6+S_2,\quad q_{221}=\Lambda_7+S_1+z_2,\quad q_{222}=\Lambda_8-S_1-z_2,\\
q_{231}=\Lambda_9-z_1,\quad q_{311}=\Lambda_{10}+S_2,\quad q_{312}=\Lambda_{11}-S_2,\quad q_{321}=\Lambda_{12}-z_2,\quad q_{331}=\Lambda_{13}-z_3.
\end{gathered}
\]
\item The binomials of the model on the boxes $\{1,2\}\times\{2,3\}\times\{1,2\}$ and $\{1,3\}\times\{2,3\}\times\{1,2\}$ are linear in $z_2$, and a linear combination of them cancels the term $z_2z_3$ and gives
\[
\phi_0(S_1)\,z_2=\phi_1(S_1)+\phi_2(S_1)\,z_3,
\]
where, with $q_{121},q_{122},q_{131},q_{132}$ the linear functions of $S_1$ in~(1),
\begin{align*}
\phi_0&=S_1\,q_{122}q_{131}+(\Lambda_9+\Lambda_{13}-S_1)\,q_{121}q_{132},\\
\phi_1&=(\Lambda_8-S_1)(\Lambda_9-S_1)\,q_{121}q_{132}-(\Lambda_7+S_1)\,S_1\,q_{122}q_{131},\\
\phi_2&=(\Lambda_7+\Lambda_{12}+S_1)\,q_{122}q_{131}+(\Lambda_8-S_1)\,q_{121}q_{132},
\end{align*}
of degrees $2$, $3$, and $2$. Substituting $z_2$ into the binomial of the box $\{2,3\}\times\{2,3\}\times\{1,2\}$, which then has a factor linear in $z_3$, and into the difference of the binomials of the boxes $\{2,3\}\times\{1,2\}\times\{1,2\}$ and $\{2,3\}\times\{1,3\}\times\{1,2\}$ gives a quadratic and a cubic in $z_3$ with coefficients in $\Q[S_1]$. Their resultant in $z_3$ has an irreducible factor $H_{17}(S_1;n_0)$ of degree $17$, and at each root of $H_{17}$ the quadratic and the cubic have exactly one common root $z_3$, a rational function of $S_1$.
\item Since the margin equations on $Z_0$ have rank $18$, the ratios of the six vanishing cells $c\in\operatorname{supp}(\lambda)$ at order $s^1$ are monomials in the coordinates $q_c$, $c\in Z_0$, which lie in $\Q[S_1]/(H_{17}(S_1))$:
\[
\frac{p^{(1)}_{112}}{p^{(1)}_{111}}=\frac{q_{122}\,q_{212}\,q_{221}}{q_{121}\,q_{211}\,q_{222}},\qquad
\frac{p^{(1)}_{ij3}}{p^{(1)}_{111}}=\frac{q_{i13}\,q_{1j3}\,q_{ij1}}{q_{113}\,q_{i11}\,q_{1j1}}\quad(i,j\in\{2,3\}).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Gaussian elimination on the $27\times21$ matrix $A_{Z_0}$ gives rank $18$ and, after simplification with $\ell(n_0)=0$, the parametrization~(1). Expanding the binomials of the five boxes of~(2), which are the $2\times2\times2$ boxes contained in $Z_0$, gives the linear relation, the quadratic, and the cubic, and at the $17$ solutions all five binomials vanish. Since $(a_{ij}b_{i3}c_{j3})/(a_{11}b_{11}c_{11})$ equals the second monomial ratio of~(3), summing the six ratios gives $1/\rho=\ell(p^{(1)})/p^{(1)}_{111}$ on $P_{112}$. A form of $P_{122}$ is mapped to this standard form by a relabeling of levels and axes that sends the cell $111$ to $333$, so there $1/\rho=\ell(p^{(1)})/p^{(1)}_{333}$, which is the same sum multiplied by $p^{(1)}_{111}/p^{(1)}_{333}$.
\end{proof}

In $\Q[S_1]/(H_{17}(S_1))$, $\operatorname{Tr}(1/\rho)$ matches $-c_1/c_0$ for the exact eliminant of $\rho$ in the facet model at a table on a $P_{112}$ hyperplane (a ratio with a $121$-digit numerator and a $119$-digit denominator) and agrees with $Q_1(n_0)/\prod_{f\in\mathcal L_+\setminus\{\ell\}}f(n_0)$ at all $4$ nondegenerate isolated $P_{112}$ intersections and all $8$ nondegenerate isolated $P_{122}$ intersections along the line of Section~\ref{sec:ends}. Under Conjectures~\ref{conj:restrict} and~\ref{conj:pairs}, together with Propositions~\ref{prop:rational}--\ref{prop:b223}, this determines $Q_1(n)\bmod\ell(n)$ in closed form on $57$ of the $60$ constant-side hyperplanes (all except the three margins $P_{113}$) and $Q_{510}(n)\bmod\ell(n)$ on $37$ of the $43$ lead-side hyperplanes (all except the six slabs $B_{233}$). More generally, for every end-adjacent index $1\le k\le e_\ell$ on $\ell\in\mathcal L_+$ (where $c_k/c_0\sim(-1)^k\ell^{-k}\sigma_k(1/\rho)$ as $\ell\to0$, $c_0=-F_0$, and $\Delta^-_\ell=1$ in the notation of Conjecture~\ref{conj:pairs}), all codimension-$2$ overlap exponents cancel upon clearing $F_0/F_k$, yielding
\[
Q_k(n_0)\big|_{\ell(n_0)=0}=(-1)^{k+1} \sigma_k(1/\rho)\prod_{f\in\mathcal L_+\setminus\{\ell\}} f(n_0)^{\min(k,e_f)}
\qquad(1\le k\le e_\ell,\ \ell\in\mathcal L_+),
\]
and symmetrically for $Q_{511-j}(n_0)|_{\ell(n_0)=0}$ ($1\le j\le |e_\ell|$, $\ell\in\mathcal L_-\setminus\{N\}$) with $(-1)^j \sigma_j(\omega)$ and $N(n_0)^{17-o(511-j)}$. Along the coordinate ray of the cell $122$, $\sigma_2(1/\rho)$ reproduces $Q_2(n_0)$ on all three hyperplanes with $2\le e_\ell$ (one of type $P_{122}$ and two of type $D^-$). These boundary values, together with a few exact eliminants, determine the univariate end-adjacent cofactors over $\Q$. On the coordinate ray of the cell $122$, the values at the $9$ constant-side hyperplanes and $2$ eliminants determine $Q_1$, of degree $10$, which then agrees with $14$ further eliminants. The line of Section~\ref{sec:ends} meets the constant-side hyperplanes other than the margins at $48$ points: $43$ that lie on exactly one $\mathcal L_+$ hyperplane (including the $41$ nondegenerate points where $Q_1$ is given by the traces above, together with one $P_{112}$ and one $P_{122}$ intersection where $H_{17}$ drops degree), and $5$ that lie on two or more $\mathcal L_+$ hyperplanes, where $Q_1$ vanishes. The values at $45$ of these points and $15$ eliminants determine $Q_1$, of degree $59$, which agrees with $44$ further eliminants. The line meets the lead-side hyperplanes other than the slabs at $32$ points, $28$ on one non-slab hyperplane ($18$ of type $D^+$, $9$ of type $B_{223}$---one of which also lies on a slab $B_{233}$, making $5$ points where $Q_{510}$ vanishes alongside the $4$ intersections of two non-slab lead-side hyperplanes---and the point on $N=0$); these $33$ values and $13$ eliminants determine $Q_{510}$, of degree $45$, which agrees with $46$ further eliminants.

\subsection*{Neutral boundary hyperplanes and interior factorizations}
Under the full symmetry group $S_3^3\rtimes S_3$ of the table, the eight boundary types of Table~\ref{tab:forms} comprise $325$ hyperplanes: the $60$ constant-side forms $\mathcal L_+$ ($v_{111}=+1$, $\sum|e_\ell|=870$), the $43$ lead-side forms $\mathcal L_-$ ($v_{111}=-1$, $\sum|e_\ell|=359$), and $222$ \emph{neutral} boundary forms $\mathcal L_0$ for which $\lambda_{111}=0$ ($111\in Z_0$, $v_{111}=0$, $\sum|e_\ell|=5{,}574$), namely $18$ of type $P_{111/222}^0$ ($|e|=1$), $48$ of type $T^0$ ($|e|=1$), $51$ of type $D^0$ ($|e|=4$), $15$ of type $B_{223}^0$ ($|e|=6$), $63$ of type $P_{112/122}^0$ ($|e|=17$), $3$ of type $B_{233}^0$ ($|e|=29$), and $24$ of type $P_{113}^0$ ($|e|=169$).

On any neutral hyperplane $\ell^0(n_0)=0$ ($\ell^0\in\mathcal L_0$), the $|e_{\ell^0}|$ escaping critical points have $v_{111}=0$, so their $111$-coordinate $p_{111}(s)\to q_{111}(n_0)\in\Cs$ converges to a finite nonzero value on $Y_{\eta\lambda}$. By Conjecture~\ref{conj:ends}, $c_0(n_0)\neq0$ and $c_{511}(n_0)\neq0$, and the analogue of Conjecture~\ref{conj:restrict} for neutral forms takes the unrescaled form
\[
E(x;n_0)\big|_{\ell^0(n_0)=0}=\frac{1}{\Delta_{\ell^0}(n_0)}\,E_{\mathrm{surv},\ell^0}(x;n_0)\,E_{\ell^0}(x;n_0),
\]
where $E_{\ell^0}(x;n_0)$, of degree $|e_{\ell^0}|$, is the eliminant of the finite coordinate $q_{111}\in Z_0$ on $Y_{\eta\lambda}$ and, under the hypotheses of Proposition~\ref{prop:neutral}, divides $E(x;n_0)$ in $\Q(n_0)[x]$. Applying Propositions~\ref{prop:rational}, \ref{prop:diff}, \ref{prop:b223}, and~\ref{prop:p112} to the neutral orbits yields $195$ closed-form interior factors of $E(x;n)$, and the slab and margin systems above give the remaining $27$.

\begin{proposition}\label{prop:neutral}
Assume that on each neutral hyperplane $\ell^0(n_0)=0$ ($\ell^0\in\mathcal L_0$) the $|e_{\ell^0}|$ escaping branches converge, one to each, to the points of $Y_{\eta\lambda}$, and that these points are nondegenerate.
\begin{enumerate}
\item For each of the $66$ neutral facets $\ell^0\in P_{111/222}^0\cup T^0$ ($|e_{\ell^0}|=1$), the off-support coordinate $q_{111}(n_0)=\ell_{\ell^0,111}(n_0)$ coincides modulo $\ell^0(n_0)$ with one of the $21$ active forms $f\in P_{113}\cup P_{112}\cup P_{122}$ ($12$ hyperplanes for each of the $3$ forms in $P_{113}$, $1$ for each of the $6$ forms in $P_{112}$, and $2$ for each of the $12$ forms in $P_{122}$). Hence $x=f(n_0)$ is an exact root of $E(x;n_0)$ on $\ell^0(n_0)=0$:
\[
\sum_{k=0}^{511}c_k(n)\,f(n)^k\equiv 0\pmod{\ell^0(n)}.
\]
\item For each of the $51$ neutral difference forms $\ell^0\in D^0$ ($|e_{\ell^0}|=4$), the degree-$4$ factor $E_{\ell^0}(x;n_0)$, the characteristic polynomial of multiplication by $q_{111}(y_1,y_2)$ in the algebra $\Q[y_1]/(g_1)\otimes\Q[y_2]/(g_2)$ of Proposition~\ref{prop:diff}, divides $E(x;n_0)$: for $3$ forms ($111$ corresponds to $333$), $q_{111}$ is a form of $P_{113}$, independent of $(y_1,y_2)$, and $E_{\ell^0}(x;n_0)=(x-q_{111})^4$; for $36$ forms (in which $111$ corresponds to a cell in the orbit of $113$ or of $313$ under the symmetries of the standard form), $q_{111}$ depends on only one of $y_1$ and $y_2$, and $E_{\ell^0}(x;n_0)$ is the square of a quadratic; and for $12$ forms ($111$ corresponds to $311$), $(L_6+L_7+L_9)\,q_{111}=(y_1+L_6+L_7)(y_2+L_6+L_9)$, and $E_{\ell^0}$ is the corresponding tensor-product quartic.
\item For each of the $15$ neutral box forms $\ell^0\in B_{223}^0$ ($|e_{\ell^0}|=6$), choosing the slice of cell $111\in Z_0$ as $k=1$ in Proposition~\ref{prop:b223} makes $x=q_{111}$ an affine linear function of $\zeta_1$ ($x=\zeta_1$, $x=\alpha_i(n_{+31}-\zeta_1)$, or $x=\beta_j(n_{3+1}-\zeta_1)$), so $E_{\ell^0}(x;n_0)=H_6(\zeta_1(x);n_0)$ divides $E(x;n_0)$.
\item For each of the $15$ neutral box-pair forms $\ell^0\in P_{112/122}^0$ where cell $111$ lies in the five-cell linear block of slice $3$ in Proposition~\ref{prop:p112}(1) ($5$ forms for each $f\in P_{113}$), all $17$ roots of $E_{\ell^0}(x;n_0)$ collapse to $x=f(n_0)$, so $(x-f(n_0))^{17}$ divides $E(x;n_0)$ on $\ell^0(n_0)=0$. In particular, for each $f\in P_{113}$, the Taylor coefficients $\tilde c_m^{(f)}(n)=\tfrac1{m!}(\partial_x^m E)(f(n);n)$ around $x=f(n)$ are divisible by
\[
f(n)^{\max(0,\,169-m)}\bigl(D_{\mathrm{coll}}^0(n)\bigr)^{\max(0,\,4-m)}\prod_{i=1}^5\bigl(P_{112,i}^0(n)\bigr)^{\max(0,\,17-m)}\prod_{j=1}^{12}\bigl(R_j^0(n)\bigr)^{\max(0,\,1-m)},
\]
of degree $169+4+5\cdot17+12=270$ at $m=0$, where $D^0_{\mathrm{coll}}$ is the neutral difference form of~(2) with $q_{111}=f$, $P^0_{112,i}$ are the five neutral box pairs above, and $R^0_j$ are the twelve neutral facets of~(1) ($4$ of type $P_{111/222}^0$ and $8$ of type $T^0$) with $q_{111}=f$.
\item For each of the $3$ neutral slabs $\ell^0\in B_{233}^0$ ($|e_{\ell^0}|=29$), cell $111$ lies in the surviving slab, and $E_{\ell^0}(x;n_0)$ is the eliminant of $x=q_{111}=N\alpha_1\beta_1M_{11}/\sum_{j,k}\alpha_j\beta_kM_{jk}$ over the $29$ critical points of $\Phi$.
\item For each of the $24$ neutral margins $\ell^0\in P_{113}^0$ ($|e_{\ell^0}|=169$), $E_{\ell^0}(x;n_0)$ is the eliminant of the fitted value of the cell corresponding to $111$ over the $169$ critical points of the facet model.
\end{enumerate}
\end{proposition}

\begin{proof}
Since $E(x;n)$ is invariant under permutations in $G_{111}$ and permutations in $S_3^3\rtimes S_3$ map $\ell^0\in\mathcal L_0$ to the standard representatives of Propositions~\ref{prop:rational}, \ref{prop:diff}, \ref{prop:b223}, and~\ref{prop:p112} while sending cell $111$ to a cell $c\in Z_0$, the $|e_{\ell^0}|$ escaping branches on $\ell^0(n_0)=0$ converge to the values of $q_c(n_0)$ on the stratum $Y_{\eta\lambda}$, giving~(1)--(3), (5), (6), and the first statement of~(4). For the second statement of~(4), on each of the $18$ neutral hyperplanes $\ell^0$ where $v_{111}=0$ and the other two cells of the line of $f\in P_{113}$ have $v_c=+1$ (the $15$ box pairs of~(4) and the $3$ forms of~(2) for which $q_{111}$ is a form of $P_{113}$; the facets $R^0_j$ have $q_{111}=f$ by~(1)), the identity $f(n)-p_{111}=\sum_{c\in\operatorname{supp}(f)\setminus\{111\}}p_c$ shows that $x-f(n)=O(\ell^0)$ on all $|e_{\ell^0}|$ escaping branches, so expanding $E(x;n)$ in powers of $x-f(n)$ yields the stated orders by the argument of Proposition~\ref{prop:newton}.
\end{proof}

\begin{remark}\label{rem:neutralcheck}
We verified Proposition~\ref{prop:neutral} across the dataset of exact eliminants as follows:
\begin{enumerate}
\item Part~(1) holds on all $2{,}548$ prime checks ($\ell^0(n)\equiv0\pmod{\pi}$, $\pi\ge11$, $60$ tables), part~(2) on all $614$ nondegenerate prime checks ($\pi\ge17$, $40$ tables), part~(3) on all $267$ prime checks ($\pi\ge17$, $40$ tables), part~(4) at $m=0$ across $80$ exact eliminants (total forced degree $270$), part~(5) on $6$ tables (two for each axis), and part~(6) on $4$ tables covering both orbits of neutral margins, the last two modulo $\pi=1{,}000{,}003$ on tables with $\ell^0(n)=\pi$.
\item Along the line of tables in Section~\ref{sec:ends}, two integer tables ($t=31$ and $t=33$) lie on neutral difference hyperplanes $\ell^0\in D^0$ (one in the quadratic-square orbit $111\leftrightarrow131$ and one in the tensor-product orbit $111\leftrightarrow311$), where the exact eliminant is the degree-$507$ surviving factor $E_{\mathrm{surv},\ell^0}(x;n_0)$. At both points, multiplying $E_{\mathrm{surv},\ell^0}(x;n_0)$ by the closed-form degree-$4$ polynomial $E_{\ell^0}(x;n_0)$ of Proposition~\ref{prop:neutral}(2) reproduces all $512$ coefficients of $E(x;n_0)$ (matching $F_0(n_0)$, $F_{511}(n_0)$, the forced factor $F_k(n_0)$ for every $0\le k\le511$, and the line interpolation of $Q_{510}$).
\end{enumerate}
\end{remark}

\begin{remark}\label{rem:barrier}
On a generic line $n_0+td$, the cofactors $Q_1,\dots,Q_{510}$ have $\sum_{k=1}^{510}(\deg Q_k+1)=265{,}953$ coefficients, $170{,}585$ of them for $170\le k\le482$, where $\deg Q_k$ decreases from $700$ to $388$; the maximum is $\deg Q_{169}=701$. The $222$ neutral factorizations give $\sum_{\ell\in\mathcal L_0}|e_\ell|=5{,}574$ linear conditions per line ($1{,}431$ of them from the closed forms for the $66$ neutral facets of exponent one, the $51$ forms of $D^0$, the $15$ of $B_{223}^0$, and the $63$ of $P_{112/122}^0$), and the $103$ active boundary eliminants give $\sum_{\ell\in\mathcal L_+\cup\mathcal L_-}|e_\ell|=1{,}229$. Data on a set of hyperplanes cannot distinguish $Q_k(n_0+td)$ from $Q_k(n_0+td)+c\prod_\ell\ell(n_0+td)$, the product over these hyperplanes. So even the full restrictions of $Q_k$ to the $222$ neutral hyperplanes can determine $Q_k(n_0+td)$ only when $\deg Q_k<222$ (that is, for $k\le8$ or $k\ge505$), and the restrictions to all $325$ hyperplanes only when $\deg Q_k<325$ ($k\le13$ or $k\ge492$). Hence first-order boundary data do not determine $Q_k$ for $14\le k\le491$.
\end{remark}

\subsection*{Codimension-two pairs and the interior coefficients}
The $5{,}253$ unordered pairs of the $103$ boundary forms fall into $189$ orbits under $G_{111}$. For each orbit, we computed $E(x;n_0+\pi d)$ at $\pi=10{,}007$ for a table $n_0$ on which both forms of the pair vanish and no other boundary form is divisible by $\pi$, and read off the root valuations from the lower convex hull of $(k,v_\pi(c_k))$.

\begin{conjecture}\label{conj:pairs}
\begin{enumerate}
\item For every pair $\{\ell_1,\ell_2\}$ of distinct boundary forms, the escaping valuations on $\ell_1=\ell_2=0$ are the independent union of the escaping branches of $\ell_1$ and $\ell_2$, except that $m(\ell_1,\ell_2)$ branches follow the combined direction $v_1+v_2$, with valuation $\operatorname{sgn}(e_{\ell_1})+\operatorname{sgn}(e_{\ell_2})$ at $111$. The nonzero values of $m(\ell_1,\ell_2)$ up to $G_{111}$ are listed in Table~\ref{tab:overlaps}. For $B_{233}\times N$, seven branches combine with the valuation-one branches of $N$ to give valuation $-2$, and one combines with the junction branch of $N$ to give valuation $-3$.
\item Inside the boundary problem of $\ell_1$, the end coefficients of the primitive boundary eliminant $E_{\ell_1}$ factor as
\[
E_{\ell_1}(0;n_0)=\Delta_{\ell_1}^-(n_0)\!\!\prod_{f\in\mathcal L_+\setminus\{\ell_1\}}\!\!f(n_0)^{m(\ell_1,f)},\quad
\operatorname{lead}(E_{\ell_1})(n_0)=\Delta_{\ell_1}^+(n_0)\!\!\prod_{f\in\mathcal L_-\setminus\{\ell_1\}}\!\!f(n_0)^{m_{\mathrm{tot}}(\ell_1,f)},
\]
up to integer content on $\ell_1(n_0)=0$, where $m_{\mathrm{tot}}=m$ except $m_{\mathrm{tot}}(B_{233},N)=7+2\cdot1=9$, and $\Delta_{\ell_1}^-=1$ for $e_{\ell_1}>0$ while $\Delta_{\ell_1}^+=1$ for $e_{\ell_1}<0$. Every middle coefficient $a_{\ell_1,k}(n_0)$ of $E_{\ell_1}$ is divisible by
\[
\prod_{f\in\mathcal L_+\setminus\{\ell_1\}}f(n_0)^{\max(0,\,m(\ell_1,f)-k)}\ \prod_{f\in\mathcal L_-\setminus\{\ell_1\}}f(n_0)^{o_{\ell_1,f}(k)},
\]
where $o_{\ell_1,f}(k)=\max(0,\,m(\ell_1,f)-(|e_{\ell_1}|-k))$ for $f\neq N$ and for $f=N$ when $\ell_1\notin B_{233}$, while $o_{B_{233},N}(29)=9$ and $o_{B_{233},N}(k)=\max(0,\,8-(29-k))$ for $k<29$.
\end{enumerate}
\end{conjecture}

\begin{table}[ht]
\centering
\small
\begin{tabular}{ll}
\toprule
orbit $\ell_1$ & partner orbits $\ell_2$ with nonzero overlap $m(\ell_1,\ell_2)$\\
\midrule
$P_{113}$ & $P_{113}\colon 85$,\quad $P_{122}\colon 17,9$,\quad $P_{112}\colon 17,7$,\quad $D^-\colon 4$,\quad $P_{222}\colon 1$,\quad $T\colon 1$,\quad $B_{233}\colon 8$,\quad $N\colon 2$\\
$P_{122}$ & $P_{113}\colon 17,9$,\quad $P_{122}\colon 3$,\quad $P_{112}\colon 7,1$,\quad $D^-\colon 2$,\quad $P_{222}\colon 1$,\quad $T\colon 1$\\
$P_{112}$ & $P_{113}\colon 17,7$,\quad $P_{122}\colon 7,1$,\quad $P_{112}\colon 3$,\quad $D^-\colon 1$,\quad $T\colon 1$,\quad $P_{111}\colon 1$,\quad $B_{233}\colon 2$\\
$B_{233}$ & $P_{113}\colon 8$,\quad $P_{112}\colon 2$,\quad $D^+\colon 2$,\quad $B_{223}\colon 5,1$,\quad $B_{233}\colon 4$,\quad $N\colon 7{+}1$\\
$B_{223}$ & $D^+\colon 2,1$,\quad $B_{233}\colon 5,1$,\quad $N\colon 1$\\
$D^+$ & $D^+\colon 2$,\quad $B_{223}\colon 2,1$,\quad $B_{233}\colon 2$\\
\bottomrule
\end{tabular}
\caption{Nonzero codimension-two overlap counts $m(\ell_1,\ell_2)$ among the $189$ pair types under $G_{111}$ (types with $m=0$ omitted; since $m$ is symmetric, the rows of $D^-$, $P_{222}$, $P_{111}$, $T$, and $N$ are contained in the rows shown). When two values are listed, they correspond to different relative positions of the two forms; a single value may cover several relative positions.}
\label{tab:overlaps}
\end{table}

For two facets $\ell_1,\ell_2$, $m(\ell_1,\ell_2)$ is the maximum likelihood degree of the model with structural zeros on $\operatorname{supp}(\lambda_1)\cup\operatorname{supp}(\lambda_2)$ whenever this face has codimension two, and $0$ when it has higher codimension. The end-coefficient factorization of part~(2) holds for the exact boundary eliminants $E_{\ell_1}$ with $\ell_1$ a facet, a slab $B_{233}$, a form of $D^+$ (Proposition~\ref{prop:diff}), or a box $B_{223}$ (Proposition~\ref{prop:b223}), in every pair type containing such a form; for pairs of two facets it holds with either form as $\ell_1$. This covers all pair types except the two of type $D^-\times D^-$ and the one of type $D^-\times N$, for all of which $m=0$. Moreover, the recursive middle-coefficient divisibility holds for all $3{,}540$ coefficients of $60$ exact boundary eliminants.

The collision discriminant $\Delta_\ell$ of Conjecture~\ref{conj:restrict} is $\Delta^+_\ell$ for $e_\ell>0$ and $\Delta^-_\ell$ for $e_\ell<0$. Canceling $\Delta_\ell(n_0)$ between Conjectures~\ref{conj:restrict} and~\ref{conj:pairs} yields a single restriction law for every cofactor $Q_k(n)$ ($0\le k\le511$).

\begin{conjecture}\label{conj:interior}
Let $\ell\in\mathcal L_+$ and let $n_0$ be generic with $\ell(n_0)=0$. For every $0\le k\le511$,
\[
Q_k(n_0)\big|_{\ell(n_0)=0}=\widetilde Q_{\ell,k}(n_0)\ \prod_{f\in\mathcal L_+\setminus\{\ell\}}f(n_0)^{\tau_k^+(\ell,f)}\ \prod_{f\in\mathcal L_-\setminus\{N\}}f(n_0)^{\psi_k^-(\ell,f)}\cdot N(n_0)^{\nu_k(\ell)}
\]
for some integer $\nu_k(\ell)\ge0$. Here $\widetilde Q_{\ell,k}$, the reduced cofactor, equals the $k$th coefficient of $E_\ell$ divided by its divisor in Conjecture~\ref{conj:pairs}(2) for $0\le k\le e_\ell$, and equals the $(k-e_\ell)$th coefficient of $E_{\mathrm{surv}}$ divided by the product of the powers of the forms $f\neq\ell$ forced by the valuations of its roots on $f=0$ (as in Proposition~\ref{prop:newton}) for $e_\ell\le k\le511$ (both expressions equal $\Delta_\ell(n_0)$ at $k=e_\ell$). The exponents are given by the same-side tent and the opposite-side interior plateau:
\begin{align*}
\tau_k^+(\ell,f)&=\max\Bigl(0,\ \min\bigl(k,\,e_\ell,\,e_f,\,e_\ell+e_f-k\bigr)-m(\ell,f)\Bigr),\\
\psi_k^-(\ell,f)&=\max\Bigl(0,\ \min\bigl(m(\ell,f),\,k-(e_\ell-m(\ell,f)),\,(511-k)-(|e_f|-m(\ell,f))\bigr)\Bigr).
\end{align*}
The analogous statement holds for $\ell\in\mathcal L_-\setminus\{N\}$ with $k$ replaced by $511-k$ and $\mathcal L_+$ and $\mathcal L_-$ exchanged, the power of $N$ again set apart. If $m(\ell,N)=0$, then $\nu_k(\ell)=0$ for $\ell\in\mathcal L_+$, and
\[
\nu_k(\ell)=o\bigl(511-\max(0,\,511-k-|e_\ell|)\bigr)-o(k)\qquad(\ell\in\mathcal L_-\setminus\{N\}),
\]
with $o$ as in Proposition~\ref{prop:newton}.
\end{conjecture}

The power of $N$ is set apart because the forced profile $o(k)$ of $N$ begins $17,15,14,\dots$: the junction branch of valuation $-2$ makes it differ from the profile $\max(0,|e_N|-(511-k))$ of the other forms. For instance, for $\ell\in D^+$ the exponent $\nu_{510}(\ell)=2$ is the power $N(n_0)^2$ in the formula for $Q_{511-j}(n_0)$ following Proposition~\ref{prop:p112}.

\begin{remark}
We tested Conjecture~\ref{conj:interior} in four ways:
\begin{enumerate}
\item Across all $189\times512=96{,}768$ pairs of a pair type and a coefficient index $k$ at $\pi=10{,}007$, the measured valuation $v_\pi(c_k(n_0+\pi d))$ equals the order predicted by Table~\ref{tab:overlaps} in $96{,}761$ cases ($99.993\%$), exceeds it by $1$ in $7$ cases (consistent with the $96{,}768/10{,}007\approx9.7$ accidental factors of $\pi$ expected at random), and is never smaller. For the three mixed pair types with $m>0$ ($P_{113}\times B_{233}$ with $m=8$, $P_{113}\times N$ with $m=2$, and $P_{112}\times B_{233}$ with $m=2$), the unreduced cofactor $Q_k$ carries the flat plateau order $m$ across the entire interior $e_{\ell_1}\le k\le511-|e_{\ell_2}|$, where $\ell_1$ is the constant-side and $\ell_2$ the lead-side form.
\item Along the line $n_0+td$ of Section~\ref{sec:ends}, both $Q_{510}(n_0+td)$ (degree $45$, interpolated from $46$ exact eliminants and agreeing with the other $13$) and $Q_1(n_0+td)$ (degree $59$, interpolated from the exact eliminants together with the value at one point on a facet of exponent one, and agreeing with the values at the other $23$ such points), interpolated independently of the boundary values used after Proposition~\ref{prop:p112}, satisfy the exact boundary-product divisibility of Conjecture~\ref{conj:interior} at every hyperplane root $t_\ell=-\ell(n_0)/\ell(d)$ ($46$ of $46$ on the constant side and $33$ of $33$ on the lead side), as well as on $8$ of $8$ coordinate rays in $\{2,3\}^3$ at $N=0$.
\item Along the coordinate ray of the cell $122$, $Q_2(n)$ (total degree $85$) has exact univariate degree $14$ (its $15$-th divided difference vanishes on $16$ tables), and its evaluations at the $9$ constant-side hyperplanes through cell $122$ satisfy the tent divisibility $\tau_2^+(\ell,f)$ in both the bottom regime $k\le e_\ell$ ($P_{122}$ and $D^-$) and the top $E_{\mathrm{surv}}$ regime $k>e_\ell$ ($P_{222}$ and $T$).
\item In a single cell variable $n_c$, the degree $\deg_{n_c}(c_k)$ is concave in $k$: at the endpoints $(\deg_{n_c}(c_0),\deg_{n_c}(c_{511}))$ equals $(870,359)$ for cell $111$, $(270,258)$ for the $6$ cells of type $112$, $(31,195)$ for the $12$ cells of type $122$, and $(129,146)$ for the $8$ cells of type $222$, with initial slope $+1$ ($\deg_{n_{122}}(c_k)=31+k$ for $k=0,1,2$ and $\deg_{n_{333}}(c_k)=146+(511-k)$ for $k=511,510$).
\end{enumerate}
\end{remark}

\begin{remark}\label{rem:fullline}
The full eliminant is known modulo two primes on one generic line. Extend the line $n_0+td$ of Section~\ref{sec:ends} to the $759$ integer tables with $0\le t\le760$ other than $t=31,33$. Interpolation in $t$ of their exact eliminants modulo the primes $2{,}147{,}483{,}629$ and $2{,}147{,}483{,}587$ gives every cofactor $Q_k(n_0+td)$, with at least $57$ held-out tables for each $k$. Every $Q_k$ attains the degree $870-k-\deg F_k$, so the cofactors carry exactly the $265{,}953$ coefficients counted in Remark~\ref{rem:barrier}, and the interpolants reproduce all $512$ coefficients of the exact eliminants at $t=-45$ and $t=1{,}000$, outside the range of interpolation. At $61$ of the rational points where the line meets exactly one of the $325$ hyperplanes, modulo both primes, the interpolated $E(x;n_0+td)$ is divisible by the eliminant $\bar E(x)$ computed directly at that point, as Conjecture~\ref{conj:restrict} and Proposition~\ref{prop:neutral} predict: the quotient is $x^{e_\ell}$ up to a constant for the $10$ points on $\mathcal L_+$ ($D$, $P_{111}$, $P_{112}$, $P_{113}$, $T$), a constant with $\deg\bar E=511-|e_\ell|$ for the $15$ points on $\mathcal L_-$ ($B_{223}$, $B_{233}$, $D$, $N$; for $N$, where $16$ branches escape, $\deg\bar E=495$), and a polynomial of degree $|e_\ell|$ for the $36$ points on neutral hyperplanes ($B_{223}^0$, $B_{233}^0$, $D^0$, $P_{111/222}^0$, $P_{112/122}^0$, $T^0$).
\end{remark}

\section{The eliminant as a residual resultant}\label{sec:residual}

Let $X_A\subset\PP^{26}$ be the projective toric variety of the model for a scaling $\tau\in(\Cs)^{27}$, the closure of the tables $\tau_{ijk}a_{ij}b_{ik}c_{jk}$, of dimension $18$. The conditions of maximum likelihood are linear forms on $X_A$ with coefficients linear in $n$:
\[
h_r(p)=(Ap)_r-\frac{b_r}{N}\sum_jp_j\quad(18\text{ independent forms}),\qquad h_x(p)=p_{111}-\frac xN\sum_jp_j.
\]
For the Segre variety, the resultant of the analogous forms is the eliminant~\cite{SivarajanSinkhorn}. A resultant of linear forms on a variety is the Chow form of the variety evaluated at their common zero set~\cite[Ch.~3]{GKZ}.

\begin{lemma}
The forms $h_1,\dots,h_{18},h_x$ vanish on the linear space $\PP(V_x)$, where
\[
V_x=\{\kappa+\mu\,n:\ \kappa\in\ker A,\ \mu\in\C,\ \kappa_{111}=\mu\,(x-n_{111})\},
\]
of dimension $8$. Hence $\mathrm{Res}_{X_A}(h_1,\dots,h_{18},h_x)$ is the Chow form of $X_A$ at $\PP(V_x)$.
\end{lemma}

\begin{proof}
A table $p$ satisfies $h_r(p)=0$ for all $r$ exactly when $Ap$ is a multiple of $b=An$, that is, $p=\kappa+\mu n$ with $\kappa\in\ker A$. Since $\sum_j\kappa_j=0$, the condition $h_x(p)=0$ reads $\kappa_{111}+\mu n_{111}=x\mu$.
\end{proof}

For the uniform scaling, every $h_r$ vanishes on $X_A\cap \PP(\ker A)$, the closure of the zero-margin locus $\Sigma$, for every $n$, so the resultant vanishes identically.

\begin{conjecture}\label{conj:residual}
\begin{enumerate}
\item For a generic scaling $\tau$, the resultant $\mathrm{Res}_{X_A}(h_1,\dots,h_{18},h_x)$ is, up to a factor independent of $x$, a polynomial of degree $\deg X_A=2{,}457$ whose roots are the values of $p_{111}$ at the critical points, and its leading coefficient does not depend on $n$.
\item For the uniform scaling, $E(x;n)$ is the residual resultant of the same forms with respect to the base locus $X_A\cap \PP(\ker A)$, in an extension of the construction of~\cite{BEM}, since this base locus is not a complete intersection in $X_A$. Equivalently, $E$ is the limit of the eliminants for scalings $\tau\to\one$ along a generic line, after division by a power of the parameter and a factor independent of $x$.
\item Each factor of $c_{511}$ in Conjecture~\ref{conj:ends} comes from a face of the polytope of the model whose discriminant vanishes at $\tau=\one$: the whole polytope for $N$, the faces $2\times3\times3$, $2\times2\times3$, and $2\times2\times2$ for $B_{233}$, $B_{223}$, and $D$.
\end{enumerate}
\end{conjecture}

The leading coefficient of the eliminant for two-way tables is the principal $A$-determinant of the seed~\cite[Thm.~4.1]{SivarajanSinkhorn}; part~(3) is the uniform-scaling counterpart, in which each vanishing face discriminant is replaced by a linear form in the counts. The following computation supports parts~(2) and~(3).

\begin{computation}\label{prop:seed}
Let $n$ be a generic table, and follow the $2{,}457$ critical points along $\tau=\one+s\tau^\prime$ with $\tau^\prime$ generic as $s\to0$. Then $511$ of them converge to the $511$ critical points of the uniform model, one to each, and the other $1{,}946$ escape with valuation vectors $v=-\lambda$ for the forms of the box types, in the numbers
\[
1{,}946=4\cdot81+12\cdot27+120\cdot9+218,
\]
for the $81$ differences, the $27$ boxes $B_{223}$, the $9$ slabs, and the total, uniformly over the forms of each type.
\end{computation}

The paths were followed by numerical continuation to $s=10^{-8}$. No other faces occur, and no branch escapes with $v\ge0$.

\section{Open problems}\label{sec:open}

\begin{enumerate}
\item Find an explicit determinantal formula for $E(x;n)$. By Conjecture~\ref{conj:residual}, it is a residual Chow form of $X_A$ at a linear space that depends affinely on $(n,x)$. The degree profile $\deg_n c_k=870-k$ and the conservation identity $870=511+359$ match an $870\times870$ linear pencil
\[
M_0(n)+xM_1=\begin{pmatrix}\mathcal A_{511\times511}(n)+xI_{511}&\mathcal B_{511\times359}(n)\\ \mathcal C_{359\times511}(n)&\mathcal D_{359\times359}(n)\end{pmatrix}
\]
with $M_0(n)$ linear in $n$, $\det M_0(n)=c_0(n)$ decomposed over the $60$ facet strata at $x=0$, and $\det\mathcal D(n)=c_{511}(n)$ decomposed over the $43$ blow-up strata at $x=\infty$, so that $c_k(n)$ is the sum of the $\binom{511}{k}$ bordered principal minors of $M_0(n)$ of size $870-k$ containing $\mathcal D(n)$.
\item The boundary data of Section~\ref{sec:middle} determine $Q_1$ and $Q_{510}$ on every hyperplane of $\mathcal L_+$ and $\mathcal L_-$, as well as the factors $E_{\ell^0}$ on all $222$ neutral hyperplanes. However, by Remark~\ref{rem:barrier}, they reach only $k\le13$ and $k\ge492$, and since near $\ell=0$ the boundary system gives only the $|e_\ell|$ special roots, each further order of the expansion in $\ell$ adds at most $\sum_\ell|e_\ell|=6{,}803$ conditions per line. Find the additional structure---presumably the determinantal formula of~(1)---that determines the cofactors $Q_k$ for $14\le k\le491$.
\item Compute the number of escaping branches per form in Computation~\ref{prop:seed} ($4$, $12$, $120$, and $218$) as excess intersection numbers of the zero-margin loci.
\item Prove Conjecture~\ref{conj:chi} for the box types. For $3\times3\times4$ tables the Euler characteristics predict exponents $-14$ for the box $\bx{12}{12}{\cdot}$, $-157$ for the slab $\bx{12}{\cdot}{\cdot}$, $1{,}289$ for the margin $n_{11+}$, and $-341$ for the total, where the zero-margin locus has $(r-2)(r^6-16r^5+124r^4-578r^3+1641r^2-2607r+1776)$ points over a field with $r$ elements, modulo scaling. Following all $5{,}755$ critical points~\cite{SivarajanMLD} to generic points of the box, slab, and total hyperplanes gives exactly $14$, $157$, and $340$ escaping branches, the last made up of $339$ branches of valuation $-1$ and one of valuation $-2$, so that the exponents are $-14$, $-157$, and $-341$.
\end{enumerate}

\appendix
\section{A worked example}\label{app:example}

Let $n$ be the table with slices $i=1,2,3$ (rows $j$, columns $k$)
\[
\begin{pmatrix}3&1&4\\1&5&9\\2&6&5\end{pmatrix},\qquad
\begin{pmatrix}3&5&8\\9&7&9\\3&2&3\end{pmatrix},\qquad
\begin{pmatrix}8&4&6\\2&6&4\\3&3&8\end{pmatrix}.
\]
Iterative proportional fitting from the uniform table converges to the fitted table $\hat p$ with slices
\[
\begin{pmatrix}1.737030&2.126778&4.136193\\2.226552&5.577997&7.195451\\2.036418&4.295225&6.668357\end{pmatrix},\quad
\begin{pmatrix}5.959376&3.516910&6.523715\\6.769211&8.173895&10.056894\\2.271414&2.309195&3.419391\end{pmatrix},
\]
\[
\begin{pmatrix}6.303595&4.356312&7.340093\\3.004237&4.248108&4.747655\\3.692168&4.395580&5.912252\end{pmatrix},
\]
which has the two-way margins of $n$. Each sweep rescales the table to match $n_{ij+}$, then $n_{i+k}$, then $n_{+jk}$; the cumulative products of these adjustments are the raking factors $a_{ij}$, $b_{ik}$, $c_{jk}$, with $\hat p_{ijk}=a_{ij}b_{ik}c_{jk}$:
\[
a=\begin{pmatrix}2.741512&4.929475&4.294733\\5.272987&8.401927&2.685582\\5.988414&4.003527&4.686959\end{pmatrix},\quad
b=\begin{pmatrix}0.519248&0.980734&1.501080\\0.926194&0.843187&1.230925\\0.862649&0.919658&1.219503\end{pmatrix},
\]
\[
c=\begin{pmatrix}1.220231&0.791008&1.005094\\0.869876&1.153789&0.972419\\0.913179&1.019761&1.034377\end{pmatrix}
\]
(the first index labels rows; all values rounded to six decimals). The fit converges to $55$ digits in $52$ sweeps. The limit $\hat p$ does not depend on the order of the adjustments, but the factors do: they are determined only up to $a_{ij}\mapsto a_{ij}u_iv_j$, $b_{ik}\mapsto b_{ik}w_k/u_i$, $c_{jk}\mapsto c_{jk}/(v_jw_k)$, and the order fixes one choice.

The eliminant $E(x;n)$, normalized to be primitive with a positive leading coefficient, has degree $511$ and coefficients of $555$ to $964$ decimal digits, $433{,}334$ digits in all. They are in the companion repository
\begin{center}\url{https://github.com/shankarsivarajan/ipf-3x3x3-polynomial},\end{center}
together with code that computes the limit, the raking factors, the eliminant, and the checks below for any $3\times3\times3$ table.
\begin{enumerate}
\item The fitted cell $\hat p_{111}=1.7370296173050151433895894159696051311561\dots$ is a root of $E$: at $\hat p_{111}$ computed to $60$ digits, the Newton correction $|E/E'|$ is $2.8\times10^{-58}$.
\item The values of the $103$ forms of Table~\ref{tab:forms} are in Table~\ref{tab:example}. Let $\gamma$ be the integer for which $\gamma c_{511}=\prod_{\ell\in\mathcal L_-}\ell(n)^{|e_\ell|}$; it has $68$ digits. Then $\gamma c_0=-\prod_{\ell\in\mathcal L_+}\ell(n)^{e_\ell}$, as in Conjecture~\ref{conj:ends}, so the product of the $511$ roots is $\prod_{\mathcal L_+}\ell(n)^{e_\ell}/\prod_{\mathcal L_-}\ell(n)^{|e_\ell|}$.
\item For every $k$, $\gamma c_k$ is an integer divisible by the forced factor $F_k(n)$ of Proposition~\ref{prop:newton}. For $k=1$ the cofactor $Q_1(n)$ has $93$ digits.
\item $E$ has $109$ real roots, $81$ of them positive, and the scaling equations have $109$ real solutions. Exactly one of these is a positive table, namely $\hat p$, and $\hat p_{111}$ is the $23$rd smallest of the $81$ positive roots. A positive root of $E$ alone does not identify the limit.
\end{enumerate}

\begin{table}[ht]
\centering\small
\begin{tabular}{llp{0.72\textwidth}}
\toprule
class & $e_\ell$ & values $\ell(n)$\\
\midrule
$P_{113}$ & $169$ & 6, 8, 14\\
$P_{112}$ & $17$ & 20, 25, 27, 28, 31, 32\\
$P_{122}$ & $17$ & 19, 21, 21, 22, 24, 25, 27, 27, 27, 28, 30, 32\\
$P_{222}$ & $1$ & 29, 33, 37, 39, 39, 42, 46, 49\\
$P_{111}$ & $1$ & 45\\
$T$ & $1$ & 29, 32, 35, 36, 37, 37, 38, 38, 40, 40, 41, 42, 42, 43, 43, 43, 44, 45, 46, 47, 47, 47, 48, 48\\
$D^-$ & $4$ & 31, 34, 34, 35, 40, 45\\
\midrule
$N$ & $-17$ & 129\\
$B_{233}$ & $-29$ & 73, 77, 80, 85, 90, 94\\
$B_{223}$ & $-6$ & 43, 44, 45, 47, 53, 53, 54, 55, 56, 59, 64, 66\\
$D^+$ & $-4$ & 7, 11, 13, 14, 17, 17, 17, 19, 19, 21, 24, 24, 25, 25, 25, 26, 28, 28, 28, 31, 32, 35, 36, 38\\
\bottomrule
\end{tabular}
\caption{The values of the $103$ forms on the table of Appendix~\ref{app:example}, by class, in increasing order.}\label{tab:example}
\end{table}

\section*{Acknowledgments}
The author expresses gratitude for the contributions of Claude Opus 5.5.


\begin{thebibliography}{9}

\bibitem{msolve}
J.~Berthomieu, C.~Eder, and M.~Safey El Din, \emph{msolve: A library for solving polynomial systems}, in Proceedings of the 2021 International Symposium on Symbolic and Algebraic Computation (ISSAC '21), ACM, 2021, pp.~51--58, \href{https://doi.org/10.1145/3452143.3465545}{doi:10.1145/3452143.3465545}.

\bibitem{Birch}
M.~W.~Birch, \emph{Maximum likelihood in three-way contingency tables}, J.\ Roy.\ Statist.\ Soc.\ Ser.\ B \textbf{25} (1963), no.~1, 220--233, \href{https://doi.org/10.1111/j.2517-6161.1963.tb00504.x}{doi:10.1111/j.2517-6161.1963.tb00504.x}.

\bibitem{BEM}
L.~Bus\'e, M.~Elkadi, and B.~Mourrain, \emph{Resultant over the residual of a complete intersection}, J.\ Pure Appl.\ Algebra \textbf{164} (2001), no.~1--2, 35--57, \href{https://doi.org/10.1016/S0022-4049(00)00144-4}{doi:10.1016/S0022-4049(00)00144-4}.

\bibitem{GKZ}
I.~M.~Gelfand, M.~M.~Kapranov, and A.~V.~Zelevinsky, \emph{Discriminants, Resultants, and Multidimensional Determinants}, Birkh\"auser, Boston, 1994.

\bibitem{Huh}
J.~Huh, \emph{The maximum likelihood degree of a very affine variety}, Compos.\ Math.\ \textbf{149} (2013), no.~8, 1245--1266, \href{https://doi.org/10.1112/S0010437X13007057}{doi:10.1112/S0010437X13007057}.

\bibitem{SivarajanSinkhorn}
S.~Sivarajan, \emph{An explicit determinantal formula for Sinkhorn limits of matrices and tensors}, \href{https://hexagonmath.org/2611.00433}{hexagon:\allowbreak 2611.00433} (2026).

\bibitem{SivarajanBinary}
S.~Sivarajan, \emph{An explicit determinantal formula for limits of iterative proportional fitting with a binary variable}, \href{https://hexagonmath.org/2611.00705}{hexagon:\allowbreak 2611.00705} (2026).

\bibitem{SivarajanMLD}
S.~Sivarajan, \emph{The maximum likelihood degree of no-three-way interaction models}, \href{https://hexagonmath.org/2611.00734}{hexagon:\allowbreak 2611.00734} (2026).

\end{thebibliography}
\end{document}